\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[textwidth=158mm,textheight=238mm,centering,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype,xcolor}
\definecolor{ink}{RGB}{22,66,89}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered=true,
  pdfdisplaydoctitle=true,pdflang={en},
  pdftitle={Counting, indexing and sampling under dense incidence constraints},
  pdfsubject={Approximate counting, reversible indexing and exact uniform sampling},
  pdfauthor={Lucas Wolff}]{hyperref}

\title{Counting, indexing and sampling\\[2pt]under dense incidence constraints}
\author{Lucas Wolff}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\LARGE\bfseries\@title\par}\medskip
    {\large\@author\par}
  \end{center}}
\makeatother
\numberwithin{equation}{section}
\newtheorem{dc}{Theorem}
\newtheorem{dd}{Theorem}
\newtheorem{ddp}{Theorem}
\newtheorem{de}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\tr}{\mathsf T}
\newcommand{\cX}{\mathcal X}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\mass}{\mathcal N}
\newcommand{\irange}[1]{[0,#1)\cap\Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\DeclareMathOperator{\dist}{dist}

\begin{document}
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\maketitle

\begin{abstract}
Binary tables with given margins and graphs with given degrees fit a
common model. Each edge of a dense graph on $n$ vertices receives an
integer-valued letter, and we prescribe the signed sum at each vertex.
Distinct letters may have the same value. Assume lattice compatibility,
bounded alphabet sizes and values, span one on every edge, linear spectral
gaps and a bounded saddle point. The saddle point need not be supplied.
For rational $0<\varepsilon<1/2$, we estimate the number $Z$ of solutions
to relative error $\varepsilon$. A single reversible index places
all solutions in a range of length at most
$(1+\varepsilon)Z$, filling an initial interval of length at least
$(1-\varepsilon)Z$. Estimating the count, computing the endpoints,
encoding, recognizing occupied positions and decoding take deterministic
worst-case bit time polynomial in the input length, $n$ and $1/\varepsilon$
per query. We enclose the completion counts for all choices of letters
at one vertex simultaneously. We control the sum of the interval widths
and reserve extra space on paths where the saddle point is at risk.
For $Z>0$, one exact uniform sample takes expected polynomial time and
uses at most $\log_2 Z+2+O(n^{-2})$ fresh fair bits in expectation.
\end{abstract}

\section{The problem and the results}\label{sec:intro}

How many arbitrary bits can we encode in a binary table with given margins?
Conversely, how many bits suffice to store \emph{every} such table? If we knew
the exact count of completions of each prefix, we could give the tables
consecutive indices. Approximate counts present two difficulties. An index
reserved for decoding bits must be occupied, and even a table with an
extremely unlikely prefix must receive an index.

Consider the \(4\times4\) tables with all row and column sums two.
Fix the first row \(1100\). If the second row repeats it, the last two
rows are forced. If it is \(0011\), the third row can be any of six
choices and forces the fourth. Each other second row leaves two columns
of residual sum one to split, giving two completions. Thus there are
\(6(1+6+4\cdot2)=90\) tables. Suppose we give each table a distinct
index from 0 to 98 and fill the first 81 positions. Even with nine
unused positions we attain both optimal lengths. We can turn six bits
into a table since \(2^6\le81\), and store any table in seven bits since
\(99\le2^7\). Neither length can improve since \(2^6<90<2^7\).

In larger tables there can be exponentially many choices for one row.
We will compute sums over all choices with a specified prefix, allowing us
to locate a row one letter at a time. The same issue arises for
subgraph degrees and orientation scores.

\subsection{Signed incidence constraints}\label{sec:model}
Let \(H\) be a simple graph on \(r\ge2\) labelled vertices, given explicitly. Each edge \(e=ij\)
has a column \(a_e\in\Z^r\) supported on its endpoints, with entries
\(a_{ie},a_{je}\in\{1,-1\}\) there. Put \(A=(a_e)_e\). Edge \(e\) has an
ordered alphabet \(\mathcal L_e\) of at most \(M\) letters. A letter
\(\alpha\) has an integer value \(y(\alpha)\) of absolute value at most \(Y\).
The gcd of all value differences on \emph{each} edge is one. We count
strings of letters, so equal values retain their multiplicities. Write
\begin{equation}\label{eq:constraints}
  \cX(d)=\left\{(\alpha_e)_e:\ \sum_e a_e y(\alpha_e)=d\right\},
  \qquad Z(d)=|\cX(d)|,\qquad d\in\Z^r.
\end{equation}
Use \(0,1\) with two plus signs for prescribed degrees. On a bipartite
host this gives binary tables, and bounded entries can use larger alphabets.
For orientations choose a reference direction for each edge. A reversal
changes the two outdegrees by \(-1,+1\), so use difference columns and
subtract the reference scores from the target.

Set \(\sigma_e=-a_{ie}a_{je}\), so \(a_e=\pm(\mathbf e_i-\sigma_e\mathbf e_j)\).
A switch at a vertex negates its row of \(A\) and its target coordinate.

The signing is \emph{balanced} if switches can make every column a
difference. Test this by propagation and use the switched data throughout
in this case. For the ordinary Laplacian
\(L_H\) require \(\lambda_2(L_H)\ge\gamma r\). In particular \(H\) is
connected. The remaining conditions and normalizations are
\[
\begin{array}{lcccc}
\toprule
 &\text{matrix condition}& U &\text{compatibility}&\rho\\
\midrule
\text{balanced}&AA^\tr=L_H&\1^\perp&\sum_i d_i=0&\sqrt r\\
\text{unbalanced}&AA^\tr\succeq\gamma r I&\R^r&\sum_i d_i\text{ even}&2\\
\bottomrule
\end{array}
\]
Compatibility is membership in the integer column lattice. Indeed switch
along a spanning tree. Its differences generate the zero-sum lattice,
and in the unbalanced case a remaining column of sum \(\pm2\) supplies the
even-sum lattice. Switching preserves parity. The span condition makes
this also the lattice generated by changes of letters.

We seek independent letter probabilities for which the expected vertex
sums match the targets. The parameters form a vector \(\beta\),
called a field. Define
\[
 \psi_e(t)=\log\sum_{\alpha\in\mathcal L_e}e^{t y(\alpha)},\qquad
 \Psi(\beta)=\sum_e\psi_e(a_e^\tr\beta).
\]
Under a real field \(\beta\), draw letters independently. Each particular
letter \(\alpha\) on \(e\) has probability
\(\exp(t_e y(\alpha)-\psi_e(t_e))\), where \(t_e=a_e^\tr\beta\).
The random value \(Y_e\) has mean \(\mu_e=\psi'_e(t_e)\) and variance
\(v_e=\psi''_e(t_e)>0\). For \(D=\sum_e a_eY_e\) the mean is
\(\bar d=\nabla\Psi(\beta)\). Write
\begin{equation}\label{eq:notation}
 Q=\nabla^2\Psi(\beta)=\sum_e v_e a_ea_e^\tr,\qquad C=Q^+,\qquad
 \mass_r=\frac{\rho}{(2\pi)^{\dim U/2}\sqrt{\det_U Q}} .
\end{equation}
The inverse and determinant use Euclidean coordinates on \(U\), with \(C\)
extended by zero on \(U^\perp\).

Call the instance \emph{tame} if the above structural conditions hold and
there is a saddle \(\beta\in U\) with \(\bar d=d\) and
\(\|\beta\|_\infty\le B\). This saddle is unique by strict convexity on \(U\)
and need not be supplied. At this field every solution has
probability \(e^{-S}\), where \(S=\Psi(\beta)-d^\tr\beta\) is the product
entropy. Consequently
\begin{equation}\label{eq:count}
 Z(d)=e^S p_H(d),\qquad p_H(d')=\PP\{D=d'\}.
\end{equation}
Conditioning on \(D=d\), when possible, gives the uniform law on solutions.

The bounds \(M,Y,B\) and \(\gamma>0\) are fixed throughout. We may use
rational outer bounds and a positive rational lower bound on the gaps.
All estimates are uniform for these promises. We write \(O_\infty\) for a
bound in maximum norm. Logarithms are natural unless marked otherwise.

\subsection{Four results}\label{sec:results}
Theorems~\ref{thm:dc} and~\ref{thm:dd} both estimate \(Z\). In the first,
the accuracy exponent is fixed in advance. In the second, the relative
tolerance is part of the input. Theorem~\ref{thm:ddp} controls all choices
of a row at once. Theorem~\ref{thm:de} uses that control to index and
sample solutions.

Assume compatibility and tameness in the following statements. For a random variable \(W\) write
\(\kappa_j(W)=j![z^j]\log\E e^{zW}\), as a formal moment identity
without complex conjugation. Take \(X\) centered Gaussian on \(U\) with
covariance \(C\), and set
\[
 c_{e,l}=\ii^l\kappa_l(Y_e)/l!,\qquad
 R^{(a)}(X)=\sum_e\sum_{l=3}^a c_{e,l}(a_e^\tr X)^l .
\]

\begin{dc}[Count and bias]\label{thm:dc}
For each fixed integer \(P\ge1\), with \(a=4P+24\), as \(r\to\infty\),
\begin{equation}\label{eq:dc}
 Z(d)=e^S\mass_r\exp\left\{\sum_{j=1}^a
       \frac{\kappa_j(R^{(a)}(X))}{j!}+O_P(r^{-P})\right\}.
\end{equation}
The correction in the exponent is real and bounded. Eventually \(Z(d)>0\).
Uniformly in \(e\), \(\E[Y_e\mid D=d]=\mu_e+O(r^{-1})\). For fixed \(P\)
the formula gives relative error \(O_P(r^{-P})\) in deterministic
polynomial bit time.
\end{dc}

We charge the full input bit length, including the representation of
the rational tolerance \(0<\eps<1/2\). Incompatible instances are empty.
At or below a fixed computable size we enumerate exactly
\emph{before} using positivity. This matters even at the mean. Give every
edge of a triangle two plus signs and letters of values \(0,0,0,2,3\).
The gaps are \(3,1\), and field zero gives the compatible mean \((2,2,2)\).
The equations force every edge to take the missing value one.

\begin{dd}[Relative counting]\label{thm:dd}
For \(Z=Z(d)\) a deterministic algorithm returns a rational
\(\widehat Z\) satisfying \(|\widehat Z-Z|\le\eps Z\) in time polynomial in
the input length, \(r\) and \(1/\eps\).
\end{dd}

A \emph{row} at vertex \(i\) specifies all letters incident to \(i\) in a
fixed order. It is admissible if it satisfies the equation at \(i\).
Let \(Z_x\) count completions of row \(x\). Use integer
\(K\ge\max\{K_0,\log(r+1)\}\), with \(K_0,\Lambda\) sufficiently large
fixed integers. We allow fixed changes in the promised bounds on
induced graphs, always retaining the type of signing.

\begin{ddp}[Simultaneous row bounds]\label{thm:ddp}
Suppose \(r-1\ge\Lambda K\) and deleting \(i\) preserves the type and
linear gaps. In \(e^{O(K)}\) bit time one can construct implicit rational
bounds for all admissible rows satisfying
\begin{equation}\label{eq:ddp}
 0\le b_x^-\le Z_x\le b_x^+,\qquad
 \sum_x(b_x^+-b_x^-)\le e^{-K} Z.
\end{equation}
In the same time per prefix one can sum either expression exactly over its
admissible extensions, also after multiplication by a supplied rational
polynomial in the row values of degree \(O(1+K/\log(r/K))\) with coefficients
of polynomial bit length in \(r+K\).
\end{ddp}

We sum the bounds exactly. The total width can be small relative to \(Z\)
even when the width for a rare row is large relative to \(Z_x\)
(Section~\ref{sec:prefix}).

One deletion automatically preserves the required gaps for large \(r\).
Extend a test vector by zero, losing at most one on the diagonal of each
unweighted form. The new lower bound \(\gamma r-1\) also precludes a
change from unbalanced to balanced. A long sequence needs more care.

Write \(n\) for the starting order and \(\mathcal I_m=\irange{m}\).
\begin{de}[Reversible indexing and sampling]\label{thm:de}
For each \(\eps\) there are integers \(L_0,U_0\) and one injection \(I\)
on \(\cX=\cX(d)\) such that
\begin{equation}\label{eq:de}
 \mathcal I_{L_0}\subseteq I(\cX)\subseteq\mathcal I_{U_0},\qquad
 (1-\eps)Z\le L_0\le Z\le U_0\le(1+\eps)Z .
\end{equation}
Computing both endpoints, evaluating \(I\), recognizing its image and
inverting on the image take deterministic worst-case time polynomial in
the input length, \(n\) and \(1/\eps\). At \(Z=0\) both endpoints are zero.
For \(Z>0\), exact uniform sampling takes expected polynomial time and at
most \(\log_2 Z+2+O(n^{-2})\) fresh fair bits in expectation for one output.
\end{de}

For \(Z>0\), the filled interval lets us encode \(\floor{\log_2 L_0}\)
arbitrary bits in a solution. Conversely, \(\ceil{\log_2 U_0}\) bits
suffice to store any solution. We can detect each unused position,
or \emph{hole}, in the upper range.

The index may depend on the tolerance. We claim no general polynomial
algorithm for exact counts or lexicographic ranks. The constants need
not be practical. Appendix~\ref{app:bits} compares both lengths and the
sampling cost with their information bounds on three families.

\begin{samepage}
\lead{Plan of the proof}
The local probabilities of the product law give DC
(Section~\ref{sec:local}). For DD we combine a remainder bound uniform
in the expansion order with a separate algorithm for \emph{absolute}
error that also works far from the mean (Section~\ref{sec:compute}).
Keeping a whole row symbolic gives Theorem~\ref{thm:ddp}
(Section~\ref{sec:row}). The pointwise bounds
reserve room for every child, while the summed error limits wasted space.
For DE we move all guaranteed occupied pieces to the front. The bias
bound in DC lets us reserve extra space for one change of vertex order
if the saddle is at risk (Sections~\ref{sec:interval}--\ref{sec:cover}).
Section~\ref{sec:sampling} samples by drawing an index and rejecting holes.
\par\end{samepage}

\subsection*{Related work}
\addcontentsline{toc}{subsection}{Related work}
\lead{Asymptotic counts}
Barvinok and Hartigan~\cite[Theorem~1.4 and \S2.5]{BH} use maximum entropy
and a Gaussian correction for graphs and binary tables. For binary graph
factors, Isaev and McKay~\cite[Theorems~1.2 and 1.4, Lemma~3.2(b)]{IM} give
closely related fixed-order cumulant, edge and inverse-Hessian estimates,
allowing much sparser degrees. Isaev, McKay and
Zhang~\cite[Theorems~1.1 and 5.1]{IMZ} give fixed-order expansions for
Eulerian orientations, which cover regular tournaments and, by directing
ones from rows to columns and zeros conversely, half-full binary tables.
Isaev, Iyer and McKay~\cite[Theorem~1]{IIM} give a leading term for
orientations with prescribed outdegrees. Theorem~\ref{thm:dc} treats the
dense tame cases in a common framework covering both lattices, mixed
signs and bounded alphabets with multiplicities. It also bounds bit
complexity at each fixed order.

\lead{Exact and approximate counting}
For general inputs in unary, Liu and Meng~\cite[Corollaries~1.2--1.3]{LM}
prove that exactly counting binary matrices or nonnegative integer tables
with prescribed margins, or labelled simple graphs with prescribed degrees,
is \(\#\mathrm{P}\)-complete under polynomial-time nonadaptive Turing
reductions. Panova~\cite[Theorem~1.1]{Panova}
independently proved the two matrix cases under polynomial-time Turing
reductions. These results do not establish hardness under the tame
promise or for relative approximation.

Gopalan et al.~\cite[Theorem~1.3]{Gopalan} give a deterministic fully
polynomial approximation scheme (FPTAS) for nonnegative integer tables with a
fixed number of rows. Two unrefereed OpenAI repository preprints report
fully polynomial randomized approximation schemes without density or
tameness assumptions. One covers tables of varying dimensions with
individual cell bounds, including forbidden cells, and bounded integral
flows~\cite[Theorem~1.1 and Corollary~8.1]{OAIfpras}. After switching,
the flow case includes balanced signings with one letter per integer
in an interval on each edge. Chen and Liu~\cite[Corollaries~C.21--C.22]{CL}
allow log-concave multiplicities on these intervals. Fixed \(M,Y\) bound
total capacity and log weight range polynomially. Their randomized scheme,
stated in an arithmetic oracle model, is fully polynomial in bit time
here~\cite[Remark~A.4 and (35)]{CL},
since the oracles compute products of multiplicities and factorial ratios
of polynomial bit length.

The other OpenAI preprint covers prescribed-degree subgraphs of any
explicitly listed simple graph~\cite[Corollary~10.1]{OAImatch}.
A bijection extends this to every
signing when each alphabet consists of one \(0\) and one \(1\).
At each negative incidence
write \(-x=(1-x)-1\) and raise the target there by one. For like signs the
two bits agree, so use one edge. For opposite signs they sum to one,
so subdivide the edge and give the new vertex degree one.

Theorem~\ref{thm:dd} gives a deterministic FPTAS for growing tame instances.
Its tradeoff between truncation order and work parallels
Yi's diffuse Gaussian truncation for dense perfect matchings and
zero-field Ising models~\cite[Theorems~1.1--1.2 and 2.3]{Yi}.
Here enumerating all subsets of the edge set costs \(2^{\Theta(r^2)}\).
Above the fixed enumeration cutoff we use Lemma~\ref{lem:absolute}
when the graph is too small for Lemma~\ref{lem:local} at the requested
precision.

\begin{samepage}
\lead{Coding}
Ordentlich and Roth~\cite[\S1 and \S4]{OR} encode bits into a subset
of the binary arrays with fixed row and column densities. They choose
one column at a time using descendant lower bounds and coefficient
extraction for prefixes. On balanced square arrays their guaranteed
input length lies within \(\log_2 n+O(1)\) bits of
\(\log_2 Z\). Trevisan, Vadhan and Zuckerman~\cite[Theorem~7.3]{TVZ} compress
samplable self-reducible flat sources via approximate arithmetic coding to
expected variable length \(H+O(1)\) with shared randomness. Here we construct
one deterministic worst-case index that fills an initial interval and
represents every solution.
\par\end{samepage}

\lead{Exact sampling}
Jerrum, Valiant and Vazirani~\cite{JVV} relate randomized approximate
counting and almost uniform generation for self-reducible problems.
Here a fixed deletion order can lose the saddle promise
(Section~\ref{sec:orders}). G\"obel, Liu, Manurangsi and
Pappik~\cite[Theorems~1--2]{GLMP} convert rapid mixing into exact
sampling. They count chain steps at unit cost and assume the transition
matrix can be computed in time polynomial in the number of states.
They also give an exact sampler for bipartite perfect
matchings. With the corrected mixing bound for regular
graphs~\cite[corrigendum, Theorem~1]{CDG} and the
bound for binary tables with feasible margins~\cite[Theorem~2.2]{FQW},
these results already give exact uniform sampling in expected polynomial
time on the three families in Appendix~\ref{app:bits}. For orientations
with outdegrees \(d_v\), connect each edge node to the \(d_v\) slots
at each endpoint \(v\). A matched slot selects the tail. Each orientation lifts to
\(\prod_v d_v!\) perfect matchings, so projection preserves uniformity.

Two unrefereed OpenAI repository preprints report exact uniform sampling
in expected polynomial bit time. One covers every graphical degree list
on the complete host, using polynomial switch-chain mixing for lists of
length at least four and direct enumeration for shorter
lists~\cite[Theorem~1.1, Corollary~1.2 and \S8]{OAIswitch}.
The other covers nonnegative integer tables of varying dimensions with
arbitrary margins encoded in binary and no cell bounds or forbidden
positions~\cite[Theorem~1.1(ii) and \S6]{OAIexact}.
The chain-based exact samplers above can require exponential
tabulation and give no comparable indexing or random-bit guarantee.

DeSalvo~\cite[Theorem~1(ii)]{DeSalvo} gives an exact uniform sampler for
nonnegative integer tables using at most \(\log_2 Z+3\) expected random
bits, with time exponential in the dimensions. For a fixed integer matrix
with a row of ones and fixed positive rational weights, Tukimiya
\cite[Theorems~A--B and \S3.3]{Tukimiya} samples nonnegative integer
solutions exactly in expected quasilinear bit time as the binary-encoded
right-hand side varies. The law is proportional to \(\prod_i(w_i^{x_i}/x_i!)\)
and is generally nonuniform. With unit weights it is uniform if every
solution is binary. The expected fair-bit cost is at most the
entropy plus a model-dependent constant. The time bound gives no
polynomial guarantee as the matrix varies.

Theorem~\ref{thm:de} combines deterministic reversible indexing on growing
tame instances with rejection sampling. Index checks take worst-case
polynomial time, with no exponential fallback. Drawing an index can take
arbitrarily many flips. For \(Z>0\), one exact uniform draw takes expected
polynomial time and at most \(\log_2 Z+2+O(n^{-2})\) expected fresh fair bits.

\section*{Methodology}
\addcontentsline{toc}{section}{Methodology}
The author began this computational complexity project in September 2026
with GPT-6~Astra, continuing with GPT-6.2~Astra in November and GPT-6.3~Astra in December. The author helped shape the ideas and changes of
direction, coordinated independent AI reviews and revised the text for
clarity and coherence.

GPT-6.3~Astra helped develop the paper and check arguments and sources.
Gemini~4~Neon reviewed the literature, revised the text and checked the
revisions. The \href{https://github.com/LucBefpon/dense-incidence/tree/v1.0.0}{GitHub supplement}
tests small counts, index inversion and random-bit costs.
No proof relies on these tests.

\section{Local probabilities and the count formula}\label{sec:local}

Keep any product field in a fixed box. For a compatible integer target
\(d'\) put \(\Delta=\bar d-d'\), and assume \(\|\Delta\|_\infty\le D_0\)
for a fixed \(D_0\). We need no saddle at \(d'\). This freedom will let us
vary a row without solving new field equations for each choice.

The Gaussian has coordinates of order \(r^{-1/2}\). Each extra power
beyond the quadratic should gain another \(r^{-1/2}\), once the sum
over edge choices is controlled. We call \(l-2\) the \emph{grade} of
a power \(l\ge3\) and give the residual linear phase grade one.
Marking grade by \(z\), set
\begin{align}
 R_z(X)&=\ii z\Delta^\tr X+
   \sum_{j\ge1}z^j\sum_e c_{e,j+2}(a_e^\tr X)^{j+2},\label{eq:grade}\\
 P_t(X)&=[z^t]\exp R_z(X),\qquad
 \sum_{t\ge1}\ell_t z^t=\log\left(\sum_{t\ge0}z^t\E P_t(X)\right).
 \label{eq:formal}
\end{align}
These are formal definitions, finite at each grade. In particular the
logarithm in \eqref{eq:formal} does not require an exponential moment of
an unrestricted Gaussian polynomial.

\begin{lemma}[Local expansion]\label{lem:local}
Let \(K\ge\max\{K_0,\log(r+1)\}\) be integral and \(r\ge\Lambda K\).
With \(x=r/K\) take
\begin{equation}\label{eq:cut}
 h=10K,\qquad b=\left\lceil\frac{100K}{\lfloor\log_2 x\rfloor}\right\rceil .
\end{equation}
Then \(b\le h\) and uniformly for the shifts above,
\begin{equation}\label{eq:local}
 \frac{p_H(d')}{\mass_r}
  =\exp\left(\sum_{t=2}^{b}\ell_t\right)+O(e^{-8K})\asymp 1 .
\end{equation}
We compute through \(b\) and compare Taylor polynomials through \(h\).
\end{lemma}

\subsection{Uniform bounds}\label{sec:tools}
Choose \(p_0>0\) at most \(e^{-4BY}/M\), using the current field bound.
Each letter has probability at least \(p_0\), so
\(p_0^2\le v_e\le Y^2\) by the two-copy formula for variance.
For \(R=1/(8Y)\) the centered edge moment generating function differs
from one by at most \(e^{2YR}-1<1/3\) on \(|w|\le R\).
Its logarithm there has modulus at most one, so \(|c_{e,l}|\le R^{-l}\)
for \(l\ge2\).

Take \(J_0=\max(1,1/(\gamma p_0^2))\) and \(W=1+Y^2\). In the balanced
case augment \(Q\) to \(\widetilde Q_r=Q+\1\1^\tr\), otherwise use \(\widetilde Q_r=Q\).
The spectrum of \(\widetilde Q_r\) lies in \([r/J_0,2Wr]\). Write \(\widetilde Q_r=D_1+W_1\)
with \(D_1\) its diagonal. Since the graph is simple,
\(|(W_1)_{ij}|\le W\). For \(F=\widetilde Q_r^{-1}\),
\[
 F=D_1^{-1}-D_1^{-1}W_1D_1^{-1}+D_1^{-1}W_1 F W_1D_1^{-1}.
\]
The middle product \(W_1 F W_1\) has entries bounded by \(W^2J_0\).
Put \(J_1=1+WJ_0^2+W^2J_0^3\). Subtracting \(\1\1^\tr/r^2\) from \(F\)
in the balanced case gives
\begin{equation}\label{eq:inverse}
 \|C\|_2\le J_0/r,\qquad |C_{ij}|\le J_1/r^2\quad(i\ne j),\qquad
 \|C\|_{\infty\to\infty}\le (J_0+J_1)/r .
\end{equation}

We will need a Gaussian estimate even off a small box. Put
\[
 f_a(y)=
 \begin{cases}y^4& |y|\le a,\\ 2a^2 y^2-a^4& |y|>a.\end{cases}
 \qquad
 \min(y^4,a^2y^2)\le f_a(y)\le\min(y^4,2a^2y^2).
\]
If a centered Gaussian \(X\) on \(s\) coordinates has covariance at most
\(J I/s\), possibly singular, and \(2m a^2J\le1/4\), \(m\ge0\), then
\begin{equation}\label{eq:quartic}
 \E\exp\left(m s\sum_i f_a(X_i)\right)\le\exp(18m J^2).
\end{equation}
Indeed \(f_a\) is convex. Add independent Gaussian noise to reach covariance
\(J I/s\) and apply conditional Jensen. For each independent coordinate the
factor exceeds one by at most \(m J^2\E[N^4e^{N^2/4}]/s\le18mJ^2/s\)
with \(N\) standard normal, by \(e^w-1\le we^w\) for \(w\ge0\).
Multiplication proves the bound.

\subsection{Fourier localization}\label{sec:localize}
Write \(\phi_e(t)=\E e^{\ii tY_e}\).
There is a fixed bound \(H_{\rm sp}\) on the sum of absolute B\'ezout coefficients
expressing one by differences in any allowed alphabet, by finite enumeration.
The identity for \(1-|\phi_e(t)|^2\) as a sum over unordered pairs of letters
gives the lower bound \(p_0^2\max_{y,y'}|1-e^{\ii t(y-y')}|^2\).
Telescoping the powers in the B\'ezout identity bounds this below by
\((p_0/H_{\rm sp})^2|1-e^{\ii t}|^2\).

The probability \(p_H(d')\) is the integral of
\(e^{-\ii(d')^\tr\theta}\prod_e\phi_e(a_e^\tr\theta)\) on the \(r\)-torus
with normalized measure, by character orthogonality. Put \(z_j=e^{\ii\theta_j}\).
Its integrand has modulus bounded by
\begin{equation}\label{eq:energy}
 \exp\left(-c\sum_{e=ij}|z_i-z_j^{\sigma_e}|^2\right)
 \le e^{-c_0 r E(\theta)},\qquad
 E(\theta)=\min_{\xi}\sum_j\dist(\theta_j,\xi)^2 ,
\end{equation}
where \(c=p_0^2/(2H_{\rm sp}^2)\), distance is circular, and the centers \(\xi\)
are \(0,\pi\) in the unbalanced case and all angles in the balanced case.
Indeed the edge sum is the \(L_H\) form of \(\Re z\) plus the \(AA^\tr\)
form of \(\Im z\). It dominates \(\gamma r^2(1-u^2)\) where \(u\) is the
absolute mean of the real parts in the first case and the modulus of the
complex mean in the second. The minimum sum of squared chord distances
is \(2r(1-u)\), and a chord is at least \(2/\pi\) times the angular distance.

Choose a sufficiently small fixed \(a>0\), with all smallness conditions
below imposed together. For \(\cB=\{\|X\|_\infty\le a\}\) we will prove
\begin{equation}\label{eq:box}
  p_H(d')/\mass_r=\E[\1_{\cB}e^{R_1(X)}]+O(e^{-c_1 r}).
\end{equation}
Here \(R_1\) means the full series \eqref{eq:grade} at \(z=1\) on the box.
For small lifted angles \(u_i\) of absolute value at most \(4a\), the product
on any induced graph of order \(s\) has modulus at most
\begin{equation}\label{eq:small}
 \exp\left(-u^\tr Q_s u/2+m_0 s\sum_i u_i^4\right).
\end{equation}
Use the geometric bound on the edge logarithm from degree four on, since
odd terms are imaginary. For instance \(m_0=16R^{-4}\) works if \(8a\le R/2\),
using \((u_i\pm u_j)^4\le8(u_i^4+u_j^4)\).
Require \eqref{eq:quartic} at radius \(4a\) with \(m=2m_0,\ J=2J_0\).

\lead{Whole clusters}
First consider configurations within distance \(a\) of a common allowed
center. In the unbalanced case these form two disjoint boxes with equal
integrals, by the even target sum. In the balanced case rotation leaves the
integrand unchanged. Pin one angle to zero and lift the others within \(2a\)
of it, then subtract the arithmetic mean, including the pin. This gives a
one-to-one chart on the quotient, inside \(\|u\|_\infty\le4a\) in \(U\),
containing the entire centered box of radius \(a\). The reverse lift there
subtracts the pinned coordinate. Projection of the pinned coordinate
hyperplane onto \(U\) has Jacobian \(1/\sqrt r\), since the projected
coordinate basis has Gram matrix \(I-\1\1^\tr/r\) of size \(r-1\).
Thus the volume factor is \(\sqrt r\).

Gaussian integration now gives the normalization \(\mass_r\).
In the centered box the linear phase left over is \(\ii\Delta^\tr u\)
and the exponent after the Gaussian is exactly \(R_1\). The portion of
the chart outside the box costs \(O(e^{-c_2r})\) in these units, by
\eqref{eq:small}, Cauchy--Schwarz, \eqref{eq:quartic} and
\[
 \PP(\cB^c)\le 2r\exp(-a^2 r/(2J_0)).
\]

\lead{Outside the clusters}
Choose \(0<\delta<\min\{1/4,\gamma/4,1/(2J_0Y^2)\}\).
If \(E(\theta)>\delta r(a/4)^2\), the cost is \(e^{-\Omega(r^2)}\)
even after division by \(\mass_r\ge(4\pi Wr)^{-r/2}\).
Otherwise all but \(\delta r\) angles are within \(a/4\) of a minimizing
center. Outside the whole clusters there are \(1\le k\le\delta r\) angles
farther than \(a\) from this center. Each such outlier has at least
\(\gamma r/4\) neighbors in the inner group for large \(r\), since testing
\(L_H\) on a centered basis vector gives minimum degree \(\gamma(r-1)\)
or more. The corresponding edge phases are at distance at least \(3a/4\)
from zero. In the unbalanced case the two centers are fixed under
conjugation. These edges thus cost \(e^{-c_3rk}\) by \eqref{eq:energy}.
Discard all other factors incident to outliers in modulus.

For a fixed outlier set the remaining \(s=r-k\) angles lie in one cluster. Integrate them as above, pinning a retained angle in the balanced
case. This enlargement incurs no multiplicity for possible centers.
The induced \(\widetilde Q_s\) is a principal submatrix of \(\widetilde Q_r\) less a diagonal
between \(0\) and \(Y^2 k I\), so \(\widetilde Q_s\succeq rI/(2J_0)\).
The ratio of the principal determinant to \(\det \widetilde Q_s\) is at most
\(e^{2J_0Y^2 k}\) by \(\log(1+w)\le w\). The complementary Schur determinant
is at most \((2Wr)^k\). In the balanced case
\(\det \widetilde Q_s=s\det_{\1^\perp}Q_s\).
Thus the Gaussian normalization grows by at most
\(e^{J_0Y^2 k}(4\pi Wr)^{k/2}\). Applying \eqref{eq:quartic} on the
retained graph and summing over outlier sets costs at most a fixed
multiple of
\[
 \sum_{k\ge1}\left(r e^{J_0Y^2}\sqrt{4\pi Wr}\,e^{-c_3r}\right)^k
   = O(e^{-c_4r})
\]
in the original units. This proves \eqref{eq:box}.

\subsection{How large can a grade be?}\label{sec:pair}
For real shifts the \(\ell_t\) are real and vanish at odd grades.
For an effective \(C_*\ge1\) we claim
\begin{equation}\label{eq:bounds}
 |\ell_t|\le B_t:=r(C_*\sqrt{t/r})^t\ (t\ge2),\qquad
 \E|P_t|^2\le e^{6C_*^2}\ (2t\le r/(4C_*^2)).
\end{equation}
Gaussian moments sum over pairings of the linear forms, each pair
contributing its covariance, by expansion of the Gaussian exponential
formula. In a term of \(R_z^m/m!\), regard each of the \(m\) labelled
factors as a group. The logarithm keeps precisely the pairings connecting
all groups. Indeed, partitioning the groups into the connected components
of a pairing exponentiates the connected sum, with the factorials from
labelling. Repeated host indices and pairs within a group are allowed.
A linear group is a single term \(\ii\Delta_iX_i\), an edge group
a term \(c_{e,j+2}(a_e^\tr X)^{j+2}\).

At grade \(t\), there are \(m\le t\) groups. If \(q\) are linear, the
number of Gaussian factors is \(t+2m-2q\). Hence odd grades vanish. At even
grades the total power of \(\ii\) is even as well. In a connected pairing of
\(k=t/2+m-q\) pairs, fix one spanning tree of connections. Each of the
\(k-m+1\) other covariances is \(O(1/r)\). Sum the tree from its leaves.
For a fixed parent form, absolute covariances sum to \(O(1/r)\) over
child vertices and \(O(1)\) over child edges, by \eqref{eq:inverse}.
There are at most \(r^2\) possible root edges or \(r\) root vertices.
Each linear group therefore saves a factor \(r\), including at the root.
The resulting power of \(r\) is
\[
 r^{\,2-q-(k-m+1)}=r^{\,1-t/2}.
\]
There is no extra count of trees. The number of pairings divided by
the group factorial is at most
\[
 \frac{(3t)^{t/2+m}}{m!}\le (3t)^{t/2}e^{3t}.
\]

Apply the argument also to \(\log\E\exp(R_z(X)+\overline R_w(X))\),
conjugating the second series coefficientwise and using the \emph{same}
Gaussian. We bound the sum of absolute coefficients of total grade \(t\).
There are at most \(8^t\) choices of compositions, group types and colors. For example,
with \(D_*=\max(1,2(J_0+J_1),D_0,R^{-1})\), the constants from coefficients
and covariance sums cost at most \(D_*^{3t+k}\), so \(C_*=512D_*^5\)
suffices. Through total grade \(r/(4C_*^2)\),
\[
 \sum B_t\le C_*^2\sum_{t\ge2}t\,2^{-(t-2)}=6C_*^2 .
\]
Exponentiating this finite majorant bounds the \((t,t)\) coefficient
\(\E|P_t|^2\), proving \eqref{eq:bounds}.

Writing \(G_e=a_e^\tr X\), the first correction is
\begin{align}
 \ell_2(\Delta)
 &=\E\sum_e c_{e,4}G_e^4+
   \tfrac12\E\left(\ii\Delta^\tr X+\sum_e c_{e,3}G_e^3\right)^2
 \notag\\
 &=\ell_2(0)+\sum_j \lambda_j\Delta_j-\tfrac12\Delta^\tr C\Delta,\qquad
 \lambda_j=\tfrac12\sum_e\kappa_3(Y_e)(Ca_e)_j(a_e^\tr C a_e).
 \label{eq:ell2}
\end{align}
Here \(\lambda_j=O(1/r)\) by the covariance sums just proved.

\subsection{The increasing-order remainder}\label{sec:tail}
The coefficients in \eqref{eq:formal} use the full Gaussian, while
\eqref{eq:box} integrates over a box. We match the two through order
\(h\), controlling the tails on a fixed complex circle.

\lead{A uniform analytic bound}
On \(\cB\), \eqref{eq:grade} is analytic past \(|z|=8\) if \(16a\le R/2\).
We prove
\begin{equation}\label{eq:disk}
 \sup_{|z|\le8}\left|\E[\1_{\cB}\exp R_z]\right|=O(1).
\end{equation}
Use H\"older with three exponents 3 for the exponentials of the real parts
of the linear, cubic and remaining terms. The linear form has variance
\(\Delta^\tr C\Delta\le J_0D_0^2\) before scaling. Terms of angular degree
at least four have total absolute value at most
\(64m_0r\sum X_i^4\), by the geometric series used in \eqref{eq:small}.

For the cubic write the term as \(\ii z F(g)\), \(X=C^{1/2}g\) for a standard
Gaussian \(g\). Extend \(F\) off the box by replacing each \(G_e^3\) by
the odd primitive of \(3\min(y^2,4a^2)\) evaluated at \(G_e\). This agrees on the
box and \(\E F=0\). We have
\[
 \|\nabla_g F\|^2\le m_3 r\sum_i f_a(X_i),\qquad m_3=5000J_0 R^{-6}.
\]
Indeed \(\|C^{1/2}A\|_2^2\le 2J_0\). Before its edge coefficient the
squared derivative is at most \(144\min(y^4,a^2y^2)\). Substituting
\(|G_e|\le2\max(|X_i|,|X_j|)\) costs a factor at most 16. Sum over
edges and use \(|c_{e,3}|\le R^{-3}\).
The Maurey--Pisier Gaussian rotation argument~\cite[Theorem~2.2]{Pisier}
gives, for real \(v\),
\[
 \E e^{v(F-\E F)}
    \le\E\exp\left(\pi^2 v^2\|\nabla_g F\|^2/8\right).
\]
To see this, use Jensen to subtract an independent copy \(F(g')\).
Integrate the derivative along \(g\cos t+g'\sin t\) from \(0\) to
\(\pi/2\), then apply Jensen to the uniform integral in \(t\).
At each \(t\) the velocity is standard Gaussian independent of the
position. Its conditional exponential moment gives the displayed bound. For \(|v|\le24\), \eqref{eq:quartic} applies on the
whole space. It suffices to choose \(a\) there with \(J=2J_0\) and
\(m=\max(192m_0,72\pi^2m_3)\). This proves \eqref{eq:disk}.

\lead{Two tails and the computed order}
Choose \(\Lambda\ge 2^{10}\) large enough that
\[
 2h\le r/(4C_*^2),\qquad 8C_*\sqrt{h/r}\le1/2,\qquad
 C_*\sqrt{h/r}\le x^{-1/4},\qquad c_1\Lambda\ge 20.
\]
At \(z=1\), Cauchy's estimate in \eqref{eq:disk} bounds the Taylor tail
after grade \(h\) by \(O(8^{-h})=O(e^{-20K})\).
Its coefficients are \(\E[\1_{\cB}P_t]\), by uniform analyticity on the
compact box. Replacing them through \(h\) by \(\E P_t\) costs in total at most
\[
 (h+1)e^{3C_*^2}\sqrt{2r}\,\exp(-a^2r/(4J_0))=O(e^{-12K})
\]
by \eqref{eq:bounds}, increasing \(\Lambda\) if necessary.
By formal algebra the resulting polynomial is the truncation through
\(h\) of the entire function \(\exp(\sum_{t=2}^h\ell_t z^t)\).
On the same circle,
\[
 \sum_{t=2}^h|\ell_t|8^t
 \le64C_*^2\sum_{t=2}^h t(8C_*\sqrt{t/r})^{t-2}\le384C_*^2.
\]
The second tail is therefore also \(O(8^{-h})\).

Finally \(b\le h\) and \(b\log x\ge100(\log 2)K>64K\).
The log terms from \(b+1\) to \(h\) cost at most
\(r\sum_{t>b}x^{-t/4}\le2e^{-15K}\), since \(r\le e^K\).
At \(z=1\) the real exponent is uniformly bounded. With \eqref{eq:box} this
proves Lemma~\ref{lem:local}, including the positive lower bound after
increasing \(K_0\).\qed

\subsection{Consequences for the saddle}\label{sec:dc}
At \(\Delta=0\) use \(K=K_0+\ceil{(P+1)\log_2(r+1)}\). For sufficiently
large \(r\), \(r\ge\Lambda K\) and \(2P\le b=O_P(1)\).
Through grade \(2P\) the connected terms are exactly those of the same
grades in the cumulant sum of \eqref{eq:dc}, since neither the group count
nor any angular degree exceeds \(2P+2\). On either side, the finitely many
higher even grades start at \(2P+2\) and cost \(O_P(r^{-P})\) by the
termwise pairing bound. Reflection gives reality. This proves the count
formula by \eqref{eq:count}.

For the bias delete a single edge \(e\) and prescribe any of its letters,
of value \(y\). Each relevant gap loses at most two, so the type persists
for large \(r\). The residual target is compatible with shift
\(a_e(y-\mu_e)\) in the old law on the remaining edges. Only two coordinates
change. Hence \eqref{eq:ell2} differs from its constant term by \(O(1/r)\).
Taking \(K\) of logarithmic size again, grades at least four cost \(O(1/r)\).
All residual probabilities are thus the same positive factor times
\(1+O(1/r)\), uniformly in the letter. Reweighting and normalizing the
original letter probabilities proves the bias, without requiring an
integral zero-shift target on the smaller graph.

In particular, at every sufficiently large compatible tame instance,
\begin{equation}\label{eq:lower}
 p_H(d)\ge e^{-C_0r}/\sqrt{r!},\qquad Z(d)\ge e^{c_5r^2}.
\end{equation}
Use the spectral bounds in \(\mass_r\) and \(r!\ge(r/e)^r\) for the first.
For the second, each of \(\Omega(r^2)\) edges has entropy bounded below
since at least two letters have probability at least \(p_0\).
The computational assertion of DC follows in the next section.

\section{Computing probabilities at a requested precision}\label{sec:compute}

Four regimes of field choice and error unit appear in what follows.
At fixed sizes up to a computable threshold (the cutoff for~\eqref{eq:lower}
in Theorem~\ref{thm:dd}, and \(r\le R_{\rm fix}\) in
Section~\ref{sec:effective}) we enumerate letter strings exactly before
invoking positivity. Above that threshold, a separate logarithmic-precision
application of Lemma~\ref{lem:local} at the current saddle establishes the
mass lower bound~\eqref{eq:lower} independently of any higher requested
precision. For Theorem~\ref{thm:dd} at requested precision \(K\), we solve
the current saddle and evaluate the short expansion~\eqref{eq:local} for
relative error when \(r\ge\Lambda K\), or integrate directly via
Lemma~\ref{lem:absolute} for absolute error \(e^{-q}/\sqrt{r!}\) (converted
to relative error via~\eqref{eq:lower}) when \(r<\Lambda K\). Finally, in
the terminal indexing regime of Section~\ref{sec:terminal}, we freeze
rational odds once at entry and use Lemma~\ref{lem:absolute} with absolute
errors, which remain valid even for targets of zero or arbitrarily small
mass.

\subsection{The field and the short expansion}\label{sec:arrays}
Minimize \(\Psi(\beta)-d^\tr\beta\) in \(U\) intersected with the promised
box enlarged by one. There the Hessian lies between \(c r I_U\) and
\(C_1 r I_U\) with effective positive constants. A gradient step of length
\(1/(C_1 r)\) contracts Euclidean distances by a factor at most \(1-c/C_1\),
by integrating the Hessian along a segment. Projection is nonexpansive and
fixes the saddle. In the balanced case projection clips after a common shift,
chosen for zero sum by sorting breakpoints. Round each step before exact
rational projection. For error \(2^{-p}\), starting at zero,
\(O(p+\log(r+1))\) iterations suffice with \(p+O(\log(r+1))\) bits after
the point for the step coordinates, by summing a geometric series.

Round the weights \(v_e\) sufficiently finely and compute \(C,\det_U Q\)
by rational elimination, using the augmentation in Section~\ref{sec:tools}.
Clearing denominators and bounding minors give polynomial bit sizes.
A perturbation of norm at most half the spectral lower bound costs at
most \(O(\|\delta Q\|_2/r^2)\) in inverse norm by the inverse identity,
and \(O(\|\delta Q\|_2)\) in log determinant by integrating the trace of
the inverse times the perturbation. The fields, means, \(S\) and log
normalization thus need only polynomial working precision. Elementary
functions here and below admit polynomial bit evaluation by range reduction
and power series, including exponentiation of logs of size \(O(r^2)\).
For fixed \(P\) only polynomially many bounded-degree Gaussian moments
occur in \eqref{eq:dc}. Computing its log to error \(O(r^{-P})\) proves
the remaining assertion of DC.

For variable \(K\), set \(R_j^*=[z^j]R_z,\ H_j=\E P_j\), with \(P_0=H_0=1\)
in these recurrences. Logarithmic differentiation gives
\begin{equation}\label{eq:rec}
 tP_t=\sum_{j=1}^t jR_j^* P_{t-j},\qquad
 t\ell_t=tH_t-\sum_{j=1}^{t-1}j\ell_j H_{t-j}.
\end{equation}
Compute edge logarithms by the same scalar recursion. Reuse Gaussian
moments by exponent vector. With \(M_\alpha=\E X^\alpha\),
\(M_0=1\), for \(\alpha_i>0\) pairing a fixed copy of \(X_i\) gives
\[
 M_\alpha=\sum_{j:\,\alpha_j>\1_{i=j}}
  (\alpha_j-\1_{i=j})C_{ij}M_{\alpha-\mathbf e_i-\mathbf e_j}.
\]
The degrees of \(P_t\) in \(X,\Delta\) are at most \(3t,t\) respectively.
Even keeping all shifts symbolic, an array through \(b\) fits in
\begin{equation}\label{eq:work}
 N_b=(b+1)\binom{2r+4b}{4b}
     =\exp\big(O(b\log(2+r/b))\big)=e^{O(K)}
\end{equation}
positions, since \(b=\Theta(K/\log x)\), \(x=r/K\) and
\(\log(2+x\log x)=O(\log x)\). The same holds at any fixed multiple of
the degree. The two recurrences take \(O(b^2N_b^2)\) term pairs and the
moment recursion at most \(r\binom{r+3b}{3b}\) terms. Listing individual
pairings can exceed the bound when \(r\asymp K\). At \(r\asymp e^K\)
the array through the proof order \(h\) would have \(e^{\Theta(K^2)}\)
positions, whereas \(b\) stays bounded.

\subsection{A Fourier algorithm for arbitrary residual targets}\label{sec:cubature}
\begin{lemma}[Absolute precision]\label{lem:absolute}
For bounded product fields and the stated gaps, any integer target \(d'\)
of coordinate size \(O(r)\) and integer \(q\ge1\), one can compute
\(p_H(d')\) to absolute error \(e^{-q}/\sqrt{r!}\) in \(e^{O(r+q)}\)
bit operations. Field approximation or input access costs are charged
in addition.
\end{lemma}

\begin{proof}
Tile each circle by \(m=\ceil{\sqrt r}\) equal intervals. For a cube with
center indices \(j_1,\ldots,j_r\) modulo \(m\), let
\(B=\min_{j_0}\sum_i\dist_m(j_i,j_0)^2\), in circular index units.
Rounding the common center to the grid in \eqref{eq:energy} shows that
the supremum of the integrand in modulus is at most \(e^{C_2r-c_6B}\).
Indeed \(r/m^2\ge1/4\) and \((v-1)_+^2\ge v^2/2-1\). Allowing all
centers in the unbalanced case only weakens the bound.

Retain \(B\le B_0=C_3(r+q)\). Enumerate by center and successive coordinates
within the remaining budget, removing duplicates. At most
\[
 m e^{B_0}\left(\sum_{j\in\Z}e^{-j^2}\right)^r
\]
tuples occur, with the same bound per prefix length. Reserving half of
\(c_6 B\) for the cutoff and summing the other half over all grid centers
and offsets bounds the discarded normalized integral by
\(m^{1-r}\exp(C_4r-c_6 B_0/2)\). Since \(m^{-r}\le1/\sqrt{r!}\), choose
\(C_3\) to make this at most a quarter of the tolerance.

In a retained cube write the angle as \(t+u\) about its center \(t\).
Expand
\[
  \E\exp\{\ii(D-\bar d)^\tr(t+zu)\}
\]
in \(z\). On \(|z|=2\) its modulus is at most \(e^{C_5r}\).
Indeed the real log moment generating function of each centered value
is bounded by \(Y^2\) times half its squared argument, by integrating the
tilted variance. Now use independence and
\(\sum_e(a_e^\tr u)^2=O(r)\). Truncation at \(N=C_6(r+q)\) costs at
most \(2^{-N}e^{C_5r}\) at one. Choose \(C_6\) after \(C_3\) so this
times the retained cube count and \(m^{-r}\) is within another quarter.
Multiply the edge series through total degree \(N\) in \(u\), using at
most \(\binom{r+N}{N}\le2^{r+N}\) monomials. No division by an edge
characteristic function occurs.

Keep the remaining phase
\(e^{\ii(\bar d-d')^\tr(t+u)}\) separate. Each monomial integrates
coordinate by coordinate against this product. Set \(u_i=(\pi/m)s_i\).
On \([-1,1]\) the phase frequency is \(O(\sqrt r)\). For a power
\(u_i^{\alpha_i}\), keep the factor \((\pi/m)^{\alpha_i}/m\) outside
the integral with measure \(ds_i/2\). For scalar error \(2^{-p}\)
on this rescaled integral, integrate \(s_i^{\alpha_i}\) against a Taylor
polynomial of degree \(O(p+\sqrt r+1)\) for this exponential, by the
factorial tail bound. Compute center phases separately and take the real
part of the sum. The next section bounds numerical error by the remaining
half.
\end{proof}

\subsection{Bit costs and proof of DD}\label{sec:precision}
Here is the precision rule for all our arrays. Use \(N_0=r+K+2\)
or \(r+q+2\), replacing \(r\) by the starting size when needed.
Fields given separately can be rational or accessible to the requested
precision, with the cost of that access included. Separate positive
global factors and compute them relatively via their logarithms.
Round scalar entries to dyadics, then do exact rational polynomial
arithmetic. The choice of precision can be made before collection,
even when large terms cancel.

In detail, for a polynomial expression of degree \(d_*\) in rounded
scalars with absolute coefficient sum at most \(2^{a_*}\), and scalar
magnitudes at most \(2^{b_*}\) before and after rounding, \(b_*\ge0\),
entry errors \(2^{-p}\) cost at most
\begin{equation}\label{eq:bits}
 d_*\,2^{a_*+b_*d_*-p}
\end{equation}
by telescoping products. The three parameters have computable polynomial
bounds in \(N_0\) for the arrays constructed here. To see this, add degrees and log coefficient bounds
in products, and take maxima in sums, adding the log of the summand count
to the latter bound. After constant terms are removed, every factor in
a series power uses at least one grade. At grade \(t\), ordered compositions,
host choices and pairings contribute at most
\(2^{O(t)}r^{O(t)}(3t)^{3t/2}\) terms in the moment calculation. Products
in the formal logarithm have total grade at most the cap. Computing edge
coefficients first from ordinary moments adds only polynomial degree and
polynomial log size. Cubature uses at most \(O(r^2)\) edge factors and
\(r\) scalar integrals per product, with \(e^{O(r+q)}\) cubes and array
positions. Round the scalar integrals before collection. Row sums below
add at most \(M^r\) choices and \(O(r)\) site factors per product.
Factorials, powers of bounded letters and all scalar magnitudes have
polynomial logarithmic bounds.

Thus polynomially many bits suffice even for \(e^{-q}/\sqrt{r!}\)
or \(e^{-cK}\) with any fixed \(c\). Intermediate denominators divide
products of a common dyadic denominator and factorials through polynomial
orders, raised to polynomial powers. Indeed the recursions divide only
by order indices and any expanded term uses polynomially many factors.
Linear algebra results can first be rounded as above. Hence the indicated
operation counts give the same exponential bounds in bit time.
For a supplied extra polynomial in Theorem~\ref{thm:ddp}, use a collected
array. Even the product of all its denominators has \(e^{O(K)}\) bits,
within the same time bound. Charge any additional representation length
separately.

\lead{Proof of Theorem~\ref{thm:dd}}
At sizes up to the fixed cutoff for \eqref{eq:lower}, enumerate the
letter strings. At larger sizes choose \(K\) of size \(O(1+\log((r+1)/\eps))\), meeting the
lower bounds of Lemma~\ref{lem:local} and large enough that
\(e^{-K}\le\eps/16\). For a rational \(\eps=p/q'\) the difference of the
binary lengths of \(q'\) and \(p\), plus one, bounds
\(\log_2(1/\eps)\) from above within two. Long encodings therefore cost
reading time without inflating \(K\). When \(r\ge\Lambda K\), use
\eqref{eq:local} at zero shift. Otherwise apply Lemma~\ref{lem:absolute}
with \(q\ge C_0r+2K\) rounded up, using \eqref{eq:lower} to convert
to relative error. In both cases restore \(e^S\) in \eqref{eq:count}.
Increasing \(K_0\) and keeping numerical relative errors below \(e^{-K}\)
gives the assertion in \(e^{O(K)}\) work plus input costs.\qed

\section{One row and all its prefixes}\label{sec:row}
One call to DD for each possible row could take exponential time.
For Theorem~\ref{thm:ddp} we keep the row symbolic. Fix a vertex \(i\) and write
\(m=r-1,\ x_0=m/K\). Keep the law on the remaining edges unchanged,
using primes for its quantities. For an admissible row \(x\), write \(x_e\)
for the value of the chosen letter on \(e\) and \(p(x)\) for the product
probability of these particular letters. Subtracting the incident columns
with their chosen values leaves zero at \(i\) and preserves compatibility.
The remaining mean minus the new target \(d'_x\) is
\begin{equation}\label{eq:shift}
 \Delta_j=a_{je}(x_e-\mu_e)\quad(e=ij),\qquad
 \Delta_j=0\quad(j\text{ not adjacent to }i).
\end{equation}
Simplicity makes this a bounded shift. Hence with \(U_*=e^S\mass'_m\),
\begin{equation}\label{eq:rowmass}
 Z_x=e^S p(x)p_{H-i}(d'_x)\asymp U_* p(x)
\end{equation}
by Lemma~\ref{lem:local}. In particular every admissible row extends in
this regime.

For the row event \(\cA\) under the independent law,
\(\PP(\cA)\asymp r^{-1/2}\). Indeed its signed sum has variance
\(\sigma^2\asymp r\). On the scale \(u=\sigma\theta\) of one-dimensional
inversion the absolute integrand is bounded by \(e^{-c u^2}\) by the
edge bound in Section~\ref{sec:localize}. At the integer mean the log
integrand is \(-u^2/2+O(|u|^3/\sqrt r)\) on each fixed interval.
Choose an interval so the dominating tail is less than a quarter of
the Gaussian integral, then \(r\) large for the local error. The upper
bound \(O(r^{-1/2})\) applies at \emph{any} target. In particular,
\(Z\asymp U_*\PP(\cA)\).

\subsection{A product and two polynomials}\label{sec:envelopes}
Take \(b\) from \eqref{eq:cut} with \(m\) in place of \(r\).
In \(\exp(\sum_{t=4}^b\ell'_t z^t)\) truncate at grade \(b\) and set
\(z=1\), obtaining a polynomial \(P(x)\) of degree at most \(b\) in the
row values. The error is uniformly \(O(e^{-8K})\). Indeed on the circle
of radius \(x_0^{1/8}\) the grade-four majorant from \eqref{eq:bounds} is
\(O(x_0^{1/2}/m)\) and the ratio of consecutive majorants is at most
\[
 e^{1/2} C_*\sqrt{(t+1)/m}\,x_0^{1/8}<1/2
 \quad(4\le t<b)
\]
for large \(\Lambda\). Use Cauchy's estimate and \(b\log x_0>64K\).
In particular \(P(x)\) is bounded above and away from zero.

In \eqref{eq:ell2} exponentiate the constant, linear and diagonal terms
separately, leaving the interaction \(V\). Thus
\begin{align}
 W_x&=U_*p(x)e^{\ell'_2(0)}
       \prod_j\exp\{\lambda'_j\Delta_j-C'_{jj}\Delta_j^2/2\}
       \asymp U_*p(x),\notag\\
 V&=-\sum_{j<k} C'_{jk}\Delta_j\Delta_k,\qquad
 Z_x/W_x=P(x)e^V+O(e^{-8K}).\label{eq:V}
\end{align}
Each product factor uses just one site. We have \(|V|\le D_V\) for a fixed
\(D_V\) by \eqref{eq:inverse}. A different estimate controls the mean error.
\emph{Before conditioning on \(\cA\)}, the variables \(\Delta_j\) are
independent and centered. In the \(4s\) slots of a term of \(V^{2s}\)
a singleton index kills the expectation. Thus, for \(2s\le m\),
\begin{equation}\label{eq:moment}
 \E|V|^{2s}\le (C_7/m^2)^{2s}\sum_{j=1}^{2s}\binom mj j^{4s}
       \le (C_8s/m)^{2s}.
\end{equation}
Use \(\binom mj\le(em/j)^j\), whose right side increases up to \(m\).

Choose a rational \(E_0\ge e^{D_V}\) and write
\[
 T_s=\sum_{j=0}^{2s-1}V^j/j!,\qquad D_s=E_0 V^{2s}/(2s)!,\qquad
 s=s_{\min}+\left\lceil\frac{16K}{\lfloor\log_2 x_0\rfloor}\right\rceil .
\]
Taylor's theorem gives \(T_s-D_s\le e^V\le T_s+D_s\).
Fix \(s_{\min}\) so that \(D_s\le e^{-D_V}/8\) for all such \(s\)
using the factorial bound. Then \(T_s-D_s\ge3e^{-D_V}/4\).
Enlarge \(\Lambda\) so \(2s\le m\) and \(C_8s/m\le x_0^{-1/2}\).
Since \(s\log x_0>10K\), \eqref{eq:moment} gives
\[
 \E D_s\le E_0 x_0^{-s}=O(e^{-10K}),\qquad
 \E[D_s\mid\cA]\le \E D_s/\PP(\cA)=O(\sqrt r\,e^{-10K}).
\]
The uniform estimate keeps both bounds positive. The moment estimate makes
their total difference small.

\lead{Rational bounds}
Approximate \(P(x)(T_s\pm D_s)\) by rational polynomials \(B^\pm(x)\)
to uniform absolute error \(e^{-7K}\), and \(W_x\) by a positive rational
product \(\widetilde W_x\) to relative error \(e^{-7K}\).
Use Section~\ref{sec:precision} after substitution of the bounded values,
with the latter precision divided among the common and site factors.
The degree is at most \(b+4s\), within \eqref{eq:work}.
For \(\delta=2^{-6K}\) set
\begin{equation}\label{eq:rowbounds}
 b_x^\pm=\widetilde W_x\big(B^\pm(x)\pm\delta\big).
\end{equation}
This slack dominates the normalized errors, retaining positivity for
large enough \(K_0\). Its placement \emph{inside} the weight is important.
The pointwise bounds follow from \eqref{eq:V}, and
\[
 \sum_{x\in\cA}(b_x^+-b_x^-)
   \le C_9 U_*\sum_{x\in\cA}p(x)(D_s+\delta)
   \le C_{10}Z(\sqrt r\,e^{-10K}+\delta)\le e^{-K}Z.
\]

\subsection{Prefix sums and their meaning}\label{sec:prefix}
Fix a prefix and let \(A_e\) be the allowed letters at site \(e\), a
singleton where fixed. Write \(\widetilde W_x=\omega\prod_e f_e(\alpha_e)\).
For a monomial with powers \(\nu_e\) the required sum apart from its
coefficient is
\begin{equation}\label{eq:prefix}
 \omega [z^{d_i}]
 \prod_{e\ni i}\left(\sum_{\alpha\in A_e}
       f_e(\alpha)y(\alpha)^{\nu_e}z^{a_{ie}y(\alpha)}\right).
\end{equation}
Shift negative exponents. The span is \(O(r)\) and each letter is a
separate summand, with \(y^0=1\) also at zero. Unit factors with zero
powers count admissible extensions. A further polynomial of the stated
degree can first be multiplied in, by \eqref{eq:work}. Every prefix uses
the \emph{same} rational expressions, whose sums are exact.

For a multiplier \(w\) and nonempty set \(A\) of admissible extensions,
\[
 \left|\sum_{x\in A} w(x)(b_x^\pm-Z_x)\right|
       \le \max_{x\in A}|w(x)|\,e^{-K}Z .
\]
An empty sum is zero. Nonnegative weights preserve the directions of
the bounds. Signed weights need not, and the error scale is the parent
count, even for a prefix selecting just one child. This proves
Theorem~\ref{thm:ddp}.\qed

\lead{A rare binary row}
Take binary letters and zero field on a clique of size \(m+1\) for
large even \(m\). Each retained edge has both coefficients \(+1\).
The deleted row has coefficients \(+1\) at its own vertex and
\(\tau_j=\pm1\) at the other ends, half of each sign. The means are \(m/2\) and
\((m-1+\tau_j)/2\), with even total \(m^2/2\). The signed matrix
\(AA^\tr\) has diagonal blocks \(m\) and \((m-1)I+\1\1^\tr\) and
off-diagonal block \(\tau\), so its least eigenvalue is at least
\(m-1-\sqrt m\). On the retained clique,
\[
 C'=4((m-2)I+\1\1^\tr)^{-1},\qquad
 C'_{jk}=-4/((m-2)(2m-2))\quad(j\ne k).
\]
Thus \(\E V^2=O(m^{-2})\) before conditioning. Yet the admissible row
\(x_j=(1+\tau_j)/2\) has every \(\Delta_j=1/2\), giving
\(V=m/(4(m-2))\to1/4\). Its conditional row probability in the product
law is \(1/\binom{m}{m/2}\). For \(K\) of logarithmic size, \(s\)
stays bounded, so \(D_s\) stays bounded away from zero on this row.
Thus \((b_x^+-b_x^-)/Z_x\) in \eqref{eq:rowbounds} need not tend to
zero, even though the sum of all widths divided by \(Z\) does.

\section{Reversible intervals}\label{sec:interval}

Expose complete rows, deleting the satisfied vertex each time. Each state
\(v\) has \(Z_v\) completions, partitioned among children \(x\).
We first give the integer rule that turns estimates into an index.
Two different uses of rounding will be essential.

\subsection{The allocation rule}\label{sec:allocation}
Use ideal bounds \(F_v^-\le Z_v\le F_v^+\) for the proof alone. At \(v\)
we are given a demand \(L\) and capacity \(N\). We must inject into
\(\mathcal I_N\), filling \(\mathcal I_L\), for integers
\[
 0\le L\le\max(0,\ceil{F_v^-}),\qquad N\ge\floor{F_v^+}.
\]
These imply \(L\le Z_v\le N\) by integrality. At a leaf we may simply
enumerate. At an internal state it suffices to have signed integers
\(l_x\) and nonnegative integers \(u_x\) with
\begin{equation}\label{eq:allocation}
\begin{aligned}
 l_x&\le\ceil{F_x^-}, &\qquad \sum_x l_x&\ge\ceil{F_v^-},\\
 u_x&\ge\floor{F_x^+},& \sum_x u_x&\le\floor{F_v^+}.
\end{aligned}
\end{equation}
If \(L=0\) omit the lower conditions and pass zero demand to every child.

To distribute \(L>0\), use the lexicographic prefix tree, splitting each
alphabet in two recursively. Each part uses at most \(M\) next-letter
prefixes. Given demand \(T\) and signed totals \(S_1,S_2\), assign
\[
  T_1=\min(T,\max(0,S_1)),\qquad T_2=T-T_1 .
\]
Whenever \(T>0\), \(S_1+S_2\ge T\) by induction. In particular, if
\(T_2>0\) then \(T_2\le S_2\), even for \(S_1<0\). Zero assignments
propagate as zero. Thus the leaf assignments \(L_x\) sum to \(L\) and
\(0\le L_x\le\max(0,\ceil{F_x^-})\le Z_x\le u_x\).

Recurse with lengths \(L_x,u_x\). Put \emph{all initial pieces first},
then all tails, each in child order. A local index \(j\) in child \(x\)
becomes
\begin{equation}\label{eq:offset}
 \begin{cases}
  \sum_{y<x} L_y+j, & j<L_x,\\[2pt]
  L+\sum_{y<x}(u_y-L_y)+j-L_x,& j\ge L_x .
 \end{cases}
\end{equation}
The pieces are disjoint and the first \(L\) positions are filled.
The two sizes for any prefix are its assigned \(T\) and its upper total
minus \(T\). Descent therefore finds the offsets or recovers the child
and local index from the parent index, using only prefix sums. Reject
unused space at the end and any hole detected recursively. No descent
through a sibling's completion tree is needed, even if an empty child has
positive upper length.

For example, let two children occupy \(\{0,2\}\) and \(\{0,1,3\}\)
in ranges of lengths three and four, with demands one and two.
Formula~\eqref{eq:offset} gives \(\{0,1,2,4,6\}\), filling the first three
positions despite the hole in the first child.

\lead{Many children}
Suppose \(l'_x\le F_x^-\), \(u'_x\ge F_x^+\) are rational, and
\(\sum l'_x\ge F_v^-+2m,\ \sum u'_x\le F_v^+-2m\) for \(m\ge1\)
children. Use successive differences of the floors of the cumulative
sums of \(l'_x-1\) and \(u'_x+1\), starting at zero. Each difference
deviates from its increment by less than one in absolute value, including
for negative cumulatives. It is therefore at most \(l'_x\) or at least
\(u'_x\), respectively. The total loss is at most \(m+1\), proving
\eqref{eq:allocation}. A prefix is contiguous, so its integer sum is a
difference of two endpoint floors. Compute those cumulatives by summing
over preceding sibling prefixes, counting admissible extensions for the
unit shifts. All floors are taken on exact rationals.

\subsection{Why the order can matter}\label{sec:orders}
Even when all large suffixes retain linear gaps, the saddle can disappear.
On the complete host of order \(2d+1\), \(d\ge2\) even, prescribe degree
\(d\), with binary letters and zero field. Let \(A_0\) be the last \(d\)
vertices of any fixed order. Take all edges across this cut except a
matching saturating \(A_0\), and pair up the \(d\) affected vertices on
the other side by a matching there. This gives a solution, yet the
residual degrees on \(A_0\) are zero. No finite field can give this
mean on a clique of size \(d\ge2\).

We follow one order while the fields stay close to their initial values
and reserve space for alternatives. We use the next lemma, proved in
Appendix~\ref{app:order}, initially and at any change of order.

\begin{lemma}[Suffixes]\label{lem:orders}
For fixed gaps and \(D_2\), one can list at most \(r^J\) removal orders
in polynomial time, with effective constants independent of the array
below. In every order each suffix of size \(s\ge s_0\) retains the type
and linear gaps under new fixed bounds. For every array \((b_{ij})\) with
\(|b_{ij}|\le D_2\) and \(\sum_j b_{ij}=0\), some listed order satisfies,
on every such suffix \(S\),
\begin{equation}\label{eq:suffix}
 \left|\sum_{j\in S}b_{ij}\right|\le C_{11}s^{2/3}\qquad(i\in S).
\end{equation}
\end{lemma}

\subsection{Stability of the field}\label{sec:stability}
At a bounded field on a host with the required gaps, change the mean by
\(u\in U\), \(\|u\|_\infty\le c r\) for small fixed \(c\). The field
change \(h(u)\) exists and satisfies
\begin{equation}\label{eq:stable}
 \|h(u)\|_\infty=O(\|u\|_\infty/r),\qquad
 h(u)=Cu+O_\infty(\|u\|_\infty^2/r^2).
\end{equation}
These assertions hold analytically for complex perturbations in the same
ball in the complexification of \(U\). Indeed, after the linear term
\(Qh\), the remainder \(N(h)\) in the change of mean is
\(O_\infty(r\|h\|_\infty^2)\) with Lipschitz constant \(O(r\eta)\)
on a ball of small radius \(\eta\), by the edge disk in
Section~\ref{sec:tools}. Use \eqref{eq:inverse} to make
\(h\mapsto C(u-N(h))\) a contraction into this ball, choosing \(\eta\)
then \(c\). The iterates converge uniformly to an analytic solution,
and substitution gives \eqref{eq:stable}.

After deleting a row, compare the child field with the restricted parent
field, recentered in the balanced case. The perturbation is \(-\Delta\)
from \eqref{eq:shift}. For each retained coordinate, or each pair difference
in the balanced case, the increment \(D_j\) satisfies
\begin{equation}\label{eq:increment}
 |D_j|\le C_{12}/r,\qquad |\E D_j|\le C_{12}/r^2
\end{equation}
under the uniform law on parent solutions. Indeed \(\E\Delta\) is
\(O_\infty(1/r)\) by DC. The inverse at the restricted field is fixed
before the row is drawn, so \eqref{eq:inverse} and \eqref{eq:stable}
give the second bound. Pair differences cancel the change of centering.

\section{Covering every solution}\label{sec:cover}

Fix an indexing precision \(K=O(1+\log((n+1)/\eps))\) as detailed below.
At \(r\le r_*=L_*K\), for a large fixed integer \(L_*\), we can afford
to list the choices for one row. We solve this terminal problem first.
For \(r>r_*\), we allocate by prefixes and reserve space for one possible
change of order. Fix all tie breaks, precisions and traversal orders so
each query reconstructs the same decisions along its path.

\subsection{The last rows}\label{sec:terminal}
Enter at a tame state of order \(t\le r_*\) with an order from
Lemma~\ref{lem:orders}, choosing one if needed. We claim the allocation
task can be met for entry ideals \(Z_t(1\pm e^{-K})\), using \(e^{O(K)}\)
bit operations. Enumerate exactly at fixed bounded orders. Above that
exception, approximate \(e^{\beta_i}\) once by positive rational odds \(q_i\)
to relative error at most \((t+1)^{-4}\). Give each letter weight
\(\prod_i q_i^{a_{ie}y(\alpha)}\) and normalize separately on each edge.
This changes any string likelihood by a factor \(e^{O(t^2/(t+1)^4)}\).
For the entry target \(d\), every solution has the same exact rational
probability
\[
 w=\frac{\prod_i q_i^{d_i}}
  {\prod_e\sum_{\alpha\in\mathcal L_e}\prod_i q_i^{a_{ie}y(\alpha)}} .
\]
The entry target probability satisfies \(p_t\ge e^{-C_{13}t}/\sqrt{t!}\)
by \eqref{eq:lower}. Freeze this product law for the entire descent.

With \(s\) vertices left let \(p_s\) be the residual target probability
and \(h\) the probability of the already fixed letters divided by \(w\).
The count is exactly \(h p_s\), even if zero. For the admissible choices
of the next row,
\begin{equation}\label{eq:anticonc}
 p_s=\sum_x p(x)p_{s-1,x},\qquad \sum_x p(x)\le C_{14}/\sqrt s
\end{equation}
by the arbitrary-target row bound of Section~\ref{sec:row}.
Here \(p(x)\) uses the frozen law. Put
\[
 \delta_s=\frac{2^{-Q_0}}{\ceil{\sqrt{s!}}},\qquad
 A_s=D_{\rm t}^s\delta_s,\qquad D_{\rm t}\ge\max(1,6C_{14})
\]
with an integer \(D_{\rm t}\). Choose \(Q_0=O(t+K)\) integral with
\(Q_0\log 2\ge(C_{13}+\log D_{\rm t})t+K\). The internal ideals
\(h(p_s\pm A_s)\) are tight enough at entry since \(A_t\le e^{-K}p_t\).

Enumerate the next row choices and approximate \(p_{s-1,x}\) by
\(\widehat p_x\) within \(\delta_{s-1}\) by Lemma~\ref{lem:absolute}
at \(q=Q_0+2\), since \(\ceil{\sqrt{j!}}\le2\sqrt{j!}\). If a target
coordinate exceeds \(Y(s-2)\) in magnitude, use zero. Here we round
each child separately,
\begin{equation}\label{eq:terminal}
 \begin{aligned}
 l_x&=\ceil{h p(x)(\widehat p_x-\delta_{s-1}-A_{s-1})},\\
 u_x&=\floor{h p(x)(\widehat p_x+\delta_{s-1}+A_{s-1})}.
 \end{aligned}
\end{equation}
The child scale is \(h p(x)\), so these satisfy the child conditions
of \eqref{eq:allocation}. The real sums before rounding differ from
\(h p_s\) by at most
\[
 h(C_{14}/\sqrt s)(A_{s-1}+2\delta_{s-1})\le h A_s
\]
since \(\delta_{s-1}/\delta_s\le2\sqrt s\).
Ceilings below and floors above only improve these sums. Thus no positive
mass estimate is needed after entry. At the fixed base size at least
\(s_0\), enumerate exactly, also for any child probability needed there.
The rational likelihoods have polynomial bit length. Each step enumerates
\(e^{O(s)}\) rows, spending \(e^{O(s+Q_0)}\) per row and descending through
just one. This proves the claim.

\subsection{Reserving space for a change of order}\label{sec:potential}
Start with a gap-preserving order from Lemma~\ref{lem:orders}. Let \(J\)
bound the exponent in that lemma when applied again to a remaining
host, and take \(K\ge\log(n+1)\) with \(n^J\le e^K\).
Compare the current field \(\beta\) with the starting field \(\beta^0\).
For unbalanced graphs let \(z_j=\beta_j-\beta^0_j\) over remaining
vertices. For balanced graphs take all remaining pair differences
\((\beta_i-\beta_j)-(\beta_i^0-\beta_j^0)\), again writing \(z_j\) for
a generic term. For small fixed rational \(\lambda>0\) define
\begin{equation}\label{eq:potential}
 \Phi_r=e^{-5K}\sum_j e^{\lambda r z_j^2},\qquad
 a_r=(r+1)e^{-K},\qquad F_v^\pm=Z_v(1\pm(a_r+\Phi_r)).
\end{equation}
Use these ideals down to and including the first state that changes
order or reaches \(r_*\). They allow the terminal accuracy just proved.

For \(r>r_*\) compute \(\Phi_r\) within absolute error one by a fixed
deterministic rule. If the result is at least \(8n^J\), \emph{restart}
as in Section~\ref{sec:restart}. Otherwise call the step ordinary. Then
\(\Phi_r\le9n^J\), hence
\begin{equation}\label{eq:active}
 |z_j|\le C_{15}\sqrt{K/r}\le 1/2
\end{equation}
by taking \(L_*\) large. At an ordinary step the centered field is
therefore bounded by \(2B+1\) even in the balanced case, since a centered
coordinate is an average of pair differences. Equation~\eqref{eq:stable}
puts all children in a fixed enlarged box, including children about
to restart. This argument starts at \(\beta^0\) and justifies each field
computation by induction. Even exponentials of size \(e^{O(r)}\) can be
computed to the stated absolute precision with polynomially many bits.

\lead{Two bounds on the potential}
Use the true uniform-completion law at an ordinary step. For a retained
term write \(z=z_j,\ D=D_j\). By \eqref{eq:increment},
\begin{equation}\label{eq:drift}
 \E e^{\lambda(r-1)(z+D)^2-\lambda r z^2}
       \le \exp\{-\lambda z^2/2+C_{16}/r\}.
\end{equation}
Indeed the exponent is \(-\lambda z^2+2\lambda(r-1)zD+\lambda(r-1)D^2\).
The last term costs \(O(\lambda/r)\), the mean of the linear term costs
\(O(\lambda |z|/r)\le\lambda z^2/4+O(\lambda/r^2)\), and the log
exponential moment of the centered linear term is \(O(\lambda^2 z^2)\)
by the tilted variance bound. Choose \(\lambda\) small to absorb the latter.
When \(z^2\ge 2C_{16}/(\lambda r)\) the expected ratio is at most one.
For smaller \(z\), \(e^{\lambda r z^2}\) is bounded. Dropping deleted terms
therefore gives the first of the following inequalities,
\begin{equation}\label{eq:two}
 \sum_x\frac{Z_x}{Z_v}\Phi_{r-1}(x)\le\Phi_r+C_{17}n^2 e^{-5K},
 \qquad \max_x\Phi_{r-1}(x)\le C_{18}\Phi_r .
\end{equation}
The second holds because the exponent changes by at most a
constant for each row, by \eqref{eq:active} and \eqref{eq:increment}.
It will control the interaction with the row errors.

\lead{Computing the reserve by prefixes}
There is a rational polynomial \(g\) of row degree \(O(1+K/\log r)\) with
\begin{equation}\label{eq:maj}
 0\le g(x)-\Phi_{r-1}(x)\le e^{-3K}
\end{equation}
on every admissible row. To construct it, perturb the restricted parent
mean by \(-u\Delta(x)\) for complex \(u\), projecting onto \(U\) in
formal computations if necessary. This projection has bounded row norm
and leaves admissible shifts unchanged. For \(|u|\le\sqrt r\) the field
changes by \(O_\infty(1/\sqrt r)\) by \eqref{eq:stable}. At \(u=0\) the
retained deviations are the parent deviations. By \eqref{eq:active}
the child potential, using the analytic square, has modulus at most
\(e^{C_{19}K}\) on this disk, absorbing its at most \(n^2\) terms.
Cauchy's tail bound at one after degree \(d_*\) is
\[
 e^{C_{19}K}r^{-(d_*+1)/2}/(1-r^{-1/2}).
\]
Take \(d_*\ge 2(C_{19}+6)K/\log r\), rounding up with slack.
Approximate the truncated polynomial uniformly within \(e^{-5K}\)
and add \(2^{-5K}\), giving \eqref{eq:maj}.

At order \(j\) solve the field equation with the same linear inverse at
the restricted parent field, using only earlier orders in the nonlinear
terms. The coefficient is polynomial of degree at most \(j\) in the row,
as is the subsequent exponential coefficient after its constant factor
is separated. For the precision bound \eqref{eq:bits}, a term in the
implicit coefficient expands into a tree with \(j\) leaves and at most
\(j-1\) internal nodes, since nonlinear terms have at least two factors
of positive order. Each node uses the inverse and edge derivative arrays.
Ordered trees and their index choices contribute at most
\((r+j)^{O(j)}\) terms apart from the scalar expansions already bounded.
This gives polynomial degree and log size in the basic scalar entries.
In particular, before forming \(g\), round the retained coordinates of
\(\beta^0\) and of the restricted parent field locally to polynomially many
fractional bits in \(r+K\); since \(\Phi_{r-1}\) has at most \(r^2\) terms
with log magnitudes \(O(K)\) on active paths, \eqref{eq:stable}
and~\eqref{eq:bits} keep the rounding perturbation within the \(e^{-5K}\)
budget while ensuring that \(g\) has coefficients of bit length polynomial
in \(r+K\), as required by Theorem~\ref{thm:ddp}.
Compute by truncated series products, within \eqref{eq:work}, in
\(e^{O(K)}\) bit time.

\subsection{Paying for rounding at an ordinary step}\label{sec:budget}
Use Theorem~\ref{thm:ddp} at precision \(10K\), allowing for the lost
vertex in \(L_*\). Round \(a_{r-1}\) upwards within \(e^{-3K}\) to
\(\widehat a_{r-1}\), and put
\begin{equation}\label{eq:allocationreal}
 w_x=\widehat a_{r-1}+g(x),\qquad
 l'_x=b_x^- - w_x b_x^+,\qquad u'_x=b_x^+(1+w_x).
\end{equation}
We subtract the \emph{upper} estimate in the lower bound because
\(1-w_x\) may be negative. Since \(w_x\ge a_{r-1}+\Phi_{r-1}(x)\),
these quantities bound \(F_x^-,F_x^+\) in the required directions.

Let \(W_*=\max_x w_x=O(1+n^J)\) by the pointwise part of \eqref{eq:two}.
Relative to \(Z_x(1\pm w_x)\), the lower shortfall is
\((Z_x-b_x^-)+w_x(b_x^+-Z_x)\) and the upper excess is
\((1+w_x)(b_x^+-Z_x)\). Each sums to at most
\((1+W_*)Z_v e^{-10K}\). Since \(a_r-a_{r-1}=e^{-K}\), the average
part of \eqref{eq:two} and \eqref{eq:maj} now give
\begin{align}
 \frac{\min\{\sum_x l'_x-F_v^-,\ F_v^+-\sum_x u'_x\}}{Z_v}
 &\ge e^{-K}-C_{17}n^2e^{-5K}-2e^{-3K}-(1+W_*)e^{-10K}
 \notag\\[-2pt]
 &\ge \tfrac12 e^{-K}.\label{eq:budget}
\end{align}
This charges the summed error only once at the node, independently of
the number of prefix queries. By \eqref{eq:lower}, \(Z_v\ge e^{c_5r^2}\),
so the slack pays for twice the number of possible rows, at most \(M^r\),
as \(r>L_*K\). Apply cumulative rounding in Section~\ref{sec:allocation}
with the exact prefix sums of \eqref{eq:prefix}.

We shall also use just the upper construction, with demand zero,
\(F_v^+=Z_v(1+a_r)\), and \(\Phi,g\) omitted throughout. The same upper
calculation works along any specified gap-preserving order wherever
the current field is in the prescribed enlarged box. It allocates space
to \emph{all} immediate children, which satisfy \eqref{eq:stable} with
a fixed extra field margin. We may reject paths leaving the box if
every solution intended for this block stays inside.

\subsection{One exceptional restart}\label{sec:restart}
At a trigger \(\Phi_r\ge7n^J\). By \eqref{eq:potential} the incoming
initial demand must be zero, and the available length is at least
\(7n^J Z_v\), including the floor. Compute \(\widehat Z_v\) by DD to
\emph{relative} error \(1/10\). Since \(Z_v\ge1\) and \(a_r\le1/2\),
\[
 Z_v(1+a_r)\le 1.8Z_v\le W':=\ceil{2\widehat Z_v}
       \le2.2Z_v+1\le4Z_v.
\]
Reserve one block of width \(W'\) per order in the second list from
Lemma~\ref{lem:orders}. All the blocks fit. Use the upper construction
in each block, followed by the terminal procedure. Each block need only
inject the solutions choosing its order first, whereas its upper construction
budgets for every admissible immediate child so that the exact prefix sums
apply without filtering; paths failing the guard below simply leave unused
holes.

Here is how every solution finds a valid block. At this restart state
take the means \(\mu_e\) of its saddle once. For the remaining solution
use \(b_{ij}=a_{ie}(y_e-\mu_e)\) on \(e=ij\) and zero elsewhere, where
\(y_e\) denotes its chosen value. The row sums vanish. On a suffix \(S\)
the discrepancy in \eqref{eq:suffix} is exactly the new residual target
minus the mean under the restricted \emph{restart} field. Choose the first
order passing the tests for all suffixes of size \(s\ge r_*\), using
fixed rational approximations to the means with total error at most one
per sum and thresholds
\(\ceil{C_{11}s^{2/3}}+1\), with \(C_{11}\) rounded up. At least one
passes. Each passing suffix has true discrepancy \(O(s^{2/3})\), so
\eqref{eq:stable} gives a field within \(O(s^{-1/3})\) of the restricted
restart field, recentered when necessary, for \(s\ge r_*\). The comparisons
are all to one field, so their errors do not accumulate. This proves
coverage with a single restart.

\lead{Guarding the inverse}
Before any saddle computation on a candidate suffix of size \(s\ge r_*\)
in this block, check compatibility and repeat its discrepancy test using
the known residual target and the same approximated restart means. No
unknown letters are needed. A failure rejects. A pass certifies the
bounded saddle by \eqref{eq:stable}, even for an unintended index.
The list already guarantees the gaps. Use fixed iteration limits and
deterministic rational comparisons in both directions. Reject unused
space, verify the decoded solution, and re-encode it, accepting only at
the original index. This last test enforces the first passing order even
if several blocks could describe the solution. It preserves the inverse
on the image and excludes all duplicates.

\subsection{Effective cutoffs and endpoints}\label{sec:effective}
We detail the order of choices to make clear that the algorithms require
no advice about a particular graph.

\begin{enumerate}
\item Apply the constants of Lemma~\ref{lem:orders} twice, with discrepancy
bound \(2Y\) and the inherited gap for the second application. Use common
weaker rational gaps also allowing a single deletion, and fixed larger
field boxes. For example, allow \(2B+4\) up to the restart and
\(4B+12\) for the second order, with additional fixed margins for
recentering restricted fields, numerical solves and frozen odds.
\item For these bounds compute the atom, B\'ezout, disk and inverse
constants in Section~\ref{sec:tools}. Choose \(a\) and then \(\delta\)
as in Sections~\ref{sec:localize} and~\ref{sec:tail}. The geometric
outlier bound gives an effective exponential rate, by making its ratio
at most \(e^{-c_3r/2}\) for all sufficiently large \(r\).
Use the inequalities of Section~\ref{sec:tail} for \(\Lambda\), and
increase it for the ratio and moment bounds of Section~\ref{sec:row}.
Increase \(K_0\) so \(r\ge\Lambda K_0\) covers the localization and row
thresholds, and to absorb fixed prefactors for positivity and rational
slack. All choices can use strict rational margins.
\item Choose a fixed \(R_{\rm fix}\ge s_0\) covering the large-size
conditions for the orders, stability, localization, row inversion and
\eqref{eq:lower}. In particular impose
\(r\ge\Lambda(K_0+2+\log_2(r+1))\) for all \(r>R_{\rm fix}\).
Thus a logarithmic-precision application proves the mass lower bound
even if the requested precision is much higher. For this and the entropy
and outlier comparisons, bound \(\log r\) by \(\sqrt r\) eventually
and absorb fixed prefactors into the decreasing exponential bounds.
This gives a finite procedure for tail cutoffs. Direct enumeration is
used at fixed size \(R_{\rm fix}\) or below, including at terminal entry.
\item Fix \(\lambda\) from \eqref{eq:increment}--\eqref{eq:drift}.
Take \(K\) to be the maximum of a sufficiently large fixed integer and
\[
 \ceil{\log_2(64(n+1)/\eps)},\qquad
 \ceil{J\log_2(n+1)} .
\]
This gives \eqref{eq:budget} and
\((n+1)e^{-K}+n^2e^{-5K}\le\eps/8\).
Take \(L_*\ge\max(R_{\rm fix}+2,10\Lambda+2)\) large enough for
\eqref{eq:active}, the one-step field margins, the restart discrepancy
bound and cumulative rounding. Choose the terminal precision as in
Section~\ref{sec:terminal} last. Integer comparisons or binary lengths
with slack suffice for the algorithmic cutoffs.
\end{enumerate}

At the root \(\Phi_n\le n^2e^{-5K}\) if the ordinary construction is
needed. Compute \(\widehat Z\) within relative \(\eps/64\) by DD.
Use integrality once more and round \emph{inwards},
\begin{equation}\label{eq:root}
 L_0=\ceil{(1-\eps/4)\widehat Z},\qquad
 U_0=\floor{(1+\eps/4)\widehat Z}.
\end{equation}
Before rounding the first number lies between \((1-\eps)Z\) and
\((1-\eps/8)Z\), the second between \((1+\eps/8)Z\) and
\((1+\eps)Z\). Since \(Z\) is integral, these roundings give
\eqref{eq:de} and meet precisely the ceiling and floor requirements
at the root, also in the terminal regime. At enumerated sizes use
\(L_0=U_0=Z\).

The allocation rule now proves both inclusions by induction.
There are polynomially many row and prefix decisions on one path,
with a polynomial list at the single possible restart. The construction
costs \(e^{O(K)}\) bit operations plus polynomial input costs. In particular
a candidate index may be rejected for being out of range immediately
after reading it. This proves the deterministic assertions of DE.

\section{Exact uniform sampling}\label{sec:sampling}
Use \(\eps=(n+2)^{-4}\) and assume \(Z>0\).
Draw uniformly from \(\mathcal I_{U_0}\) and try again with fresh bits
on a hole. Each solution has exactly one accepted position, so the output
is uniform. The upper interval and recognition suffice here. Drawing from
the guaranteed initial interval alone could omit solutions.

Use Lumbroso's Fast Dice Roller~\cite[Theorem~1]{Lumbroso}.
For range length \(M'>1\) start at \((v,c)=(1,0)\). Replace this pair by
\((2v,2c+\xi)\) with a fresh fair bit \(\xi\). Whenever \(v\ge M'\),
return \(c\) if \(c<M'\), and otherwise subtract \(M'\) from both entries.
Repeat. Each doubling lists the new range once, and each subtraction
removes one full output block. After \(k\) bits exactly
\(v=2^k\bmod M'\) strings survive, with one per value in \(\mathcal I_v\).
Thus the number of flips is unbounded unless \(M'\) is a power of two.
For \(M'=1\) return zero immediately. The expected cost is
\begin{equation}\label{eq:range}
 B(M')=\sum_{k\ge0}\frac{2^k\bmod M'}{2^k}\le \log_2 M'+2 .
\end{equation}
Indeed summing \(\min(1,M'2^{-k})\) gives \(a+1+u\) for
\(M'=2^a u,\ 1\le u<2\), and \(u-1\le\log_2 u\).
For the general entropy bound see Knuth and Yao~\cite[Theorem~2.2]{KY}
and Lumbroso~\cite[(12)]{Lumbroso}.

By the Knuth--Yao tree bound~\cite[Theorem~2.1]{KY}, \(B(M')\) is optimal
for one uniform range draw using only independent fresh fair bits, with
no stored or recycled entropy across outputs. See
Lumbroso~\cite[\S\S2.1--2.2, (3)]{Lumbroso}.
At depth \(k\) at most
\(\floor{2^k/M'}\) strings can have terminated at any one output, counting
descendants of earlier leaves. This gives the same survival lower bound.
Thus \(B(Z)\) is a lower bound for the full sampler. Each fresh trial is
independent of reaching it, so the expected cost including rejections is exactly
\[
 \frac{U_0}{Z}B(U_0)\le\log_2 Z+2+O(n^{-2}),
\]
using \(U_0/Z\le1+\eps\) and \(Z\le M^{\binom n2}\).
Each bit update and each index check take worst-case polynomial time. With
\(U_0/Z\) expected trials the sampler terminates almost surely in
expected polynomial time, completing the proof of DE.\qed

\appendix
\section{Orders with expanding suffixes}\label{app:order}

\begin{proof}[Proof of Lemma~\ref{lem:orders}]
We first replace the spectral conditions by a property of short paths.
There are constants \(c>0,d_0\) such that for each ordered pair \(i\ne j\)
there are at least \(c r^{l-1}\) simple paths of some length
\(2\le l\le d_0\) from \(i\) to \(j\), for large \(r\). In the unbalanced
case this holds separately for each product of edge signs \(\sigma_e\),
allowing different lengths.

\lead{The path counts}
Let \(D\) be the degree matrix, \(P\) the random walk matrix and \(P_\sigma\)
the same matrix with signs inserted. Their symmetric conjugates by
\(D^{1/2}\) have norm at most one, by domination by the ordinary walk.
For \(P_\sigma\) in the unbalanced case the largest eigenvalue is at most
\(1-c_0\), since the normalized signed Laplacian is
\(D^{-1/2}AA^\tr D^{-1/2}\). The analogous upper bound holds for \(P\)
off the stationary direction, since
\(\min_b\sum_i D_{ii}(x_i-b)^2\le r\sum_i(x_i-\bar x)^2\).
Consequently the entries of
\[
 P((I+P)/2)^k P
\]
differ from their stationary values \(D_{jj}/\sum_i D_{ii}\) by at most
\(C_{\rm mix}(1-c_0/2)^k/r\). The signed version is bounded by this in absolute
value in the unbalanced case. Indeed laziness puts the middle spectrum
in \([0,1]\), and the outer factors in symmetric coordinates have row
and column norms \(O(r^{-1/2})\) by the minimum degree. Conjugating back
costs a bounded degree ratio.

Choose fixed \(k\) making the errors less than a quarter of the minimum
stationary entry, which is \(\Omega(1/r)\). The ordinary expression,
or its half-sum and half-difference with the signed expression, now
gives mass \(\Omega(1/r)\) for each required pair and sign. Expanding
the middle power gives a convex mixture of lengths \(2,\ldots,k+2\).
Some length works, and each walk of length \(l\) has probability
\(O_l(r^{-l})\). Repetitions cost at most \(O_l(r^{l-2})\) walks for
fixed distinct endpoints. This proves the claim with \(d_0=k+2\).

Conversely, these counts on \(s\) vertices imply linear gaps. Telescope
along a path of sign \(\tau\) and apply Cauchy--Schwarz to bound
\((x_i-\tau x_j)^2\) by \(l\) times the sum of squared signed edge
differences on the path. Average over the certified paths and sum
over endpoints. An edge belongs to \(O_l(s^{l-1})\) paths of length
\(l\) in total, canceled by the multiplicity lower bound. Ignoring signs,
the endpoint sum is \(2s\sum_i(x_i-\bar x)^2\). With both signs it is
\(4(s-1)\sum_i x_i^2\). This proves both gaps as required, and balance
is inherited by restriction.

\lead{A polynomial list}
For \(r<s_0\) use the original label order. Otherwise use \(q=18\),
\(t=2qd_0+2\) and the least prime \(p\) between \(r^4\) and \(2r^4\),
found by trial division using Bertrand's postulate. On each invocation,
number the current vertices from \(1\) to \(r\) in original label order
and evaluate all polynomials of degree less than \(t\) over \(\mathbb F_p\)
(in a fixed canonical seed order) at these field elements, which are
distinct modulo \(p\) since \(p\ge r^4>r\) for \(r\ge2\), dividing
representatives in \(\{0,\ldots,p-1\}\) by \(p\) for priorities.
Under a uniform seed these priorities are \(t\)-wise independent by
interpolation. Order by decreasing priority, breaking ties deterministically
by original label (equivalently, by local index).
The last \(s\) vertices have the \(s\) lowest priorities.
There are at most \(p^t\le r^{5t}\) seeds. Filter by the fixed path
counts below on each suffix, checkable by enumerating bounded lengths.

Fix an array as in the lemma and a size \(s\). Consider first the set
of priorities less than \(s/r\), then the larger threshold
\(\min(1,(s+s^{2/3})/r)\). Except with probability \(O(s^{-q/3})\),
the first count is within \(s^{2/3}\) of \(s\) and the second is at
least \(s\). Indeed the \(2q\)-th moment of a centered sum of bounded
multiples of the inclusion indicators is \(O(s^q)\). Singletons vanish,
and each of at most \(q\) distinct indices costs \(O(s/r)\) before the
index sum. Grid rounding changes expectations by \(O(1)\). This proves
the count bounds by Markov's inequality, with the capped threshold one
automatic. The same argument gives row discrepancy \(O(s^{2/3})\)
at the first threshold with failure \(O(s^{-q/3})\) per row, since the
full row sum is zero. It remains valid with up to two priorities fixed,
at a cost of \(O(1)\) in the sum.

For a fixed pair and required sign, count certified length-\(l\) paths
whose \(d=l-1\) internal vertices are in the first threshold set.
Their expected number is \(\Omega(s^d)\). The \(2q\)-th centered moment
is \(O(s^{2qd-q})\). Indeed a tuple with a path internally disjoint
from the rest contributes zero. Otherwise each component of the
intersection graph has at least two paths, so the union has
\(v\le2qd-q\) internal vertices. Each equality pattern has \(O(r^v)\)
choices. Its centered product costs \(O((s/r)^v)\) in absolute expectation,
since expanding the centerings charges every vertex at least once.
The estimate persists with endpoint priorities fixed, by the choice of
\(t\). Failure to reach half the mean thus has probability \(O(s^{-q})\).

On the count events the true suffix is contained in the larger threshold
set and differs from the first by \(O(s^{2/3})\) vertices, by nesting.
This changes row sums by \(O(s^{2/3})\) and path counts per pair by
\(O_l(s^{d-1+2/3})\), leaving a fixed fraction for large \(s_0\).
When taking the union bound, a relevant row or pair must have its one or
two endpoints in the larger set. Charge their inclusion probabilities
\(O(s/r)\) or \(O((s/r)^2)\) before using the conditional estimates.
Thus the failure probability is at most
\[
 C_{\rm fail}\sum_{s\ge s_0}\big((1+s)s^{-6}+s^{-16}\big)<1
\]
for a fixed \(C_{\rm fail}\) and sufficiently large \(s_0\).
All constants follow from the geometric walk estimate and finite counts
of patterns on at most \(2qd_0\) slots. The tail can be bounded by integrals.
This is effective and works for each fixed array, with the successful
order allowed to depend on it.
\end{proof}

\section{Optimal lengths and the cost of one sample}\label{app:bits}

The two endpoints of DE can determine integer bit lengths even when
they do not determine \(Z\). Consider separately the following labelled
binary families, with positive size parameter \(n\) and count \(Z_n\).
\begin{enumerate}
\item Graphs of degree \((n-1)/2\) on \(n\equiv1\pmod 4\) vertices.
\item \(n\times n\) tables with all margins \(n/2\), for even \(n\).
\item Tournaments of outdegree \((n-1)/2\) on odd \(n\) vertices.
\end{enumerate}
Each is nonempty by cyclic constructions, using respectively neighbors at
distances \(1,\ldots,(n-1)/4\) in either direction, shifts of a row with
\(n/2\) ones, and wins against the next \((n-1)/2\) vertices.
At \(n=1\) use the unique empty assignment directly. For tables \(n\)
is the side length, so the host has \(2n\) vertices.

\par\medskip\noindent
\begin{minipage}{\linewidth}
\begin{corollary}\label{cor:bits}
Use DE with \(\eps=(n+2)^{-4}\). Except at \(O(N^{2/3})\) admissible sizes
\(n\le N\), the same index realizes both the maximum input block length
\(\floor{\log_2 Z_n}\) and the minimum fixed storage length
\(\ceil{\log_2 Z_n}\) in deterministic polynomial time. Each loss is
at most one bit at the other sizes.

For generating a single output using only independent fresh fair bits (with
no stored or recycled random entropy), along one subsequence every exact
uniform sampler needs at least \(\log_2 Z_n+2-o(1)\) bits in expectation.
Along another the sampler of DE uses at most \(\log_2 Z_n+o(1)\). Averaged
over the admissible sizes through \(N\), its expected excess over
\(\log_2 Z_n\) and that of the single-output fresh-bit optimum without a
time bound both tend to
\[
 \frac12+\frac{1-\gamma_{\rm E}}{\log 2},
\]
where \(\gamma_{\rm E}\) is Euler's constant.
\end{corollary}
\end{minipage}\par

\begin{proof}
For the classical leading terms see McKay and Wormald~\cite[Theorem~1]{MW90},
Canfield and McKay~\cite[Theorem~1, case~(b)]{CM05} and
McKay~\cite[Theorem~3.1]{McKay90}, respectively. See also
\cite[Theorem~1.5]{IM} and \cite[Theorem~5.1]{IMZ}. We use DC to obtain
the error needed for the fractional logarithms. All three use zero field, with the score shift
of Section~\ref{sec:model} for tournaments. The matrices \(4Q\) are
the signless Laplacian of \(K_n\), the Laplacian of \(K_{n,n}\) after
switching, and the Laplacian of \(K_n\), respectively. They give the
required gaps for large sizes and the restricted determinants of \(Q\)
are
\[
 \left(\frac{n-2}4\right)^{n-1}\frac{2n-2}4,\qquad
 \left(\frac n4\right)^{2n-2}\frac{2n}4,\qquad
 \left(\frac n4\right)^{n-1}.
\]
For \(M_1\) edges and \(q=\dim U\), symmetry and \(\mathrm{tr}(CQ)=q\)
give \(a_e^\tr Ca_e=4q/M_1\). The centered characteristic function is
\(\cos(t/2)\), whose logarithm has fourth coefficient \(-1/192\) and
no odd terms. Thus \eqref{eq:ell2} contributes
\(-3M_1(4q/M_1)^2/192=-q^2/(4M_1)\). Higher grades cost \(O(1/n)\).
Putting \(m=\binom n2\) and \(L=\log(\pi n/2)\), DC with respective
factors \(2,\sqrt{2n},\sqrt n\) gives, in order,
\begin{equation}\label{eq:families}
 \log Z_n=
 \begin{cases}
 m\log 2-\tfrac n2 L+\tfrac12(1+\log 2),\\
 n^2\log 2-nL+\log n+\tfrac12\log(\pi/2)-1,\\
 m\log 2-\tfrac n2 L+\log n+\tfrac12\log(\pi/2)-\tfrac12
 \end{cases}
 \quad{}+O(1/n).
\end{equation}
In each case
\[
 \log_2 Z_n=M_1+f(n)+O(1/n),\qquad
 f(x)=-a x\log x+b x+c\log x+d,\quad a>0 .
\]
On \([R,2R]\), \(-f''\asymp1/R\).

\lead{Integer lengths}
Decode the first \(2^{\floor{\log_2 L_0}}\) indices for arbitrary input
bits and store any index in \(\ceil{\log_2 U_0}\) bits. These lengths
are computable by integer operations. By \eqref{eq:de} each can miss by
at most one bit, and only if \(\log_2 Z_n\) is within \(O(n^{-4})\) of
an integer.
Thus in a dyadic interval an exception requires an integer \(k\) with
\(|k-f(n)|=O(1/R)\). Partition into strips of horizontal width
\(w=\delta R^{1/3}\). The determinant of any three rows \((1,n,k)\)
in a strip is \(O(w^3/R+w/R)\), by subtracting a tangent line and using
the upper curvature bound. It is integral, hence zero for small fixed
\(\delta\) and large \(R\). The points are collinear. For three abscissas
\(x<y<z\), the gap between \(f(y)\) and the chord through the extreme
function values is at least \(c'(y-x)(z-y)/R\) by the lower curvature
bound, and \(O(1/R)\) by collinearity. Taking the extremes of a strip
and any intermediate point bounds its integer span whenever there are
at least three points. This gives \(O(1)\) points per strip and
\(O(N^{2/3})\) in total by dyadic summation. For balanced square binary
arrays, this improves the \(\log_2 n+O(1)\)-bit subset-encoder gap of
Ordentlich and Roth~\cite[\S1 and \S4]{OR} to zero bits off
\(O(N^{2/3})\) sizes and at most one bit otherwise, while also indexing
every array.

\lead{Uniform distribution}
For each fixed nonzero integer \(h\) and progression step \(p\), the
differences \(\Delta_n=h(f(n+p)-f(n))\) are monotone on large dyadic
intervals, with successive changes of magnitude \(\asymp_h1/R\)
and total range \(O_h(1)\). Thus \(O_h(\sqrt R)\) terms lie within
\(R^{-1/2}\) of an integer. On the remaining \(O_h(1)\) intervals put
\(u_n=e^{2\pi\ii h f(n)}\) and sum
\[
 u_n=(u_{n+p}-u_n)/(e^{2\pi\ii\Delta_n}-1).
\]
The reciprocal has magnitude and total variation \(O(\sqrt R)\) on
each interval, since its real part is constant and its imaginary part
is \(-\tfrac12\cot(\pi\Delta_n)\). Summation by parts gives
\(O_h(\sqrt R)\). The \(O(1/n)\) phase error costs \(O_h(1)\) on the
interval. Summing dyadically proves uniform distribution of the fractional parts
\(\{\log_2 Z_n\}\) by the Fourier criterion. Indeed vanishing normalized
sums give the integral first for trigonometric polynomials, then for
continuous periodic functions by uniform approximation and for intervals
by continuous upper and lower bounds. The same holds for
\(\{\log_2 U_0\}\) by vanishing circle distance.

\lead{Bit cost}
Put \(x=\{\log_2 D\}\). For \(x=0\) the cost is exactly \(\log_2 D\).
For \(0<x<1\) separate the first \(\floor{\log_2 D}+1\) terms of
\eqref{eq:range}. In both cases \(B(D)-\log_2 D=g(x)\), where
\[
 g(0)=0,\qquad
 g(x)=1-x+\sum_{j\ge1}2^{x-j}\{2^{j-x}\}\quad(0<x<1).
\]
The geometric tail is uniform and each term has finitely many jumps.
Thus \(g\) is Riemann integrable with
limits two at \(0+\) and zero at \(1-\). Choose successive interior
intervals approaching each end, taking the sizes large enough that
both phases stay on the same side of the endpoint. The lower bound
\(B(Z_n)\) and actual cost \((U_0/Z_n)B(U_0)=B(U_0)+o(1)\) prove
the two subsequence claims. Without a time bound enumeration attains
\(B(Z_n)\). For the means apply uniform distribution
to each sequence separately. Substitution \(v=2^{j-x}\) gives
\[
 \int_0^1 g(x)\,dx=\tfrac12+\frac1{\log 2}
                         \int_1^\infty\frac{\{v\}}{v^2}\,dv.
\]
Up to integer \(m\) the last integral is
\(\log m-\sum_{j=2}^m 1/j\), with limit \(1-\gamma_{\rm E}\).
This recovers the nonoscillatory constant in Lumbroso's uniform-range
analysis~\cite[Theorem~2]{Lumbroso}, which uniform distribution turns
into a genuine Ces\`aro limit along each progression here.
\end{proof}

\begingroup
\small\raggedright
\AddToHook{cmd/thebibliography/after}{\addcontentsline{toc}{section}{\refname}}
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}